\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage[a4paper,margin=29mm,top=25mm,bottom=27mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{13506A}
\usepackage[unicode,colorlinks,allcolors=ink,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={Xuyang Peng},
  pdftitle={Collapse and Separation in the System F-omega Typability Hierarchy},
  pdfkeywords={System F-omega, type assignment, polymorphism, endomorphisms, type size, realizability, Dialectica interpretation, Lean 4}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}
\newtheorem{ex}[thm]{Example}
\newcommand{\Fw}{F_\omega}
\newcommand{\Fs}{F_{\mathrm{sel}}}
\newcommand{\typ}{\operatorname{Typ}}
\newcommand{\Endo}{\operatorname{End}}
\newcommand{\Ht}{\operatorname{ht}}
\newcommand{\spn}{\operatorname{sp}}
\newcommand{\sq}{\mathsf{sq}}
\newcommand{\seed}{\mathsf{s}}
\newcommand{\tail}{\mathsf{t}}
\newcommand{\Dt}{\mathsf D}
\newcommand{\num}[1]{\overline{#1}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\FV}{\operatorname{FV}}
\newcommand{\N}{\mathbb N}
\newcommand{\code}{\mathcal D}
\newcommand{\tok}{\mathcal E}
\newcommand{\Tr}{\mathcal T}
\newcommand{\U}{\mathcal U}
\newcommand{\id}{\mathrm{id}}
\newcommand{\dom}{\mathrm{dom}}
\newcommand{\modest}{\operatorname{Mod}}
\newcommand{\hide}{\operatorname{hide}}
\newcommand{\obs}[3]{O_{#1}(#2,#3)}
\newcommand{\gl}[3]{g_{#1}(#2,#3)}
\newcommand{\face}[2]{\partial_{#2}^{#1}}
\newcommand{\res}[2]{{#1}|_{#2}}
\newcommand{\wk}{\mathord{\uparrow}}

\newcommand{\run}[1]{\langle #1\rangle}
\newcommand{\den}[1]{[\![#1]\!]}
\newcommand{\Dtwo}{\mathsf{2}}
\newcommand{\K}{\mathsf{K}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}

\title{Collapse and Separation in the\\System $\Fw$ Typability Hierarchy}
\author{Xuyang Peng}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We prove Urzyczyn's conjecture that every pure $\lambda$-term
typable in System $\Fw$ is typable at order one. A single free
ground variable suffices. Only binary type operators need to be
quantified, and each instantiation supplies a variable or one of
the two projections. Removing any one of these three options
strictly reduces the set of typable terms. The proof combines two uses of a variable by gluing
their tests along a fresh binary operator, even when the tests
choose different constructors of higher kind.

Requiring a type of the form $A\to A$ restores the entire strict
hierarchy. For each $r\ge 0$ we give a closed $\beta$-normal term
whose least order for such a typing is $r+1$. Iterating the witness
for $r=1$ gives terms of linear size with a single redex. Their
least possible maximum height of normal judgment types is bounded
at order two and doubly exponential at order one. We formalize
the collapse for open and closed terms, the strict hierarchy,
and the quantitative bounds in Lean~4.
\end{abstract}

\section{Introduction}

How much of the hierarchy of type operators is visible in a pure
$\lambda$-term? A derivation in System $\Fw$ may quantify over functions
from types to types, functions acting on such functions, and so on.
Erasing the type information leaves an ordinary $\lambda$-term. In 1993
Urzyczyn asked whether every term obtained in this way already admits
a derivation with operators of order at most one
\cite{TLCA,U97}. We prove that it does.

Write $\typ(S)$ for the pure terms $M$ such that
$\Gamma\vdash_S M:A$ for some context $\Gamma$ and type $A$.
We number the fragments of Girard's hierarchy \cite[Appendix~A.1]{Girard}
starting with $F_0$, ordinary System~$F$. The fragment $F_1$ allows
type operators of arbitrary finite arity acting on types.
Fix one ground variable $b$ and let $c$ range over binary operator
variables. Define $\Fs$ by the type grammar
\[
 A ::= b \mid c(A,A) \mid A\to A \mid \forall c.A .
\]
Its instantiation rule allows only a binary variable or one of
$\pi_0=\lambda a_0a_1.a_0$ and $\pi_1=\lambda a_0a_1.a_1$.

\begin{thm}[Binary projections]\label{thm:main}
For every derivation $\Gamma\vdash_{\Fw}M:A$ there are $\Delta,B$ with
\[
   |\Delta|=|\Gamma|,\qquad \Delta\vdash_{\Fs} M:B .
\]
The declarations can use the same term variables as $\Gamma$, and
$b$ suffices as the only free constructor variable in the resulting
judgment. In particular,
\[
 \typ(F_0)\subsetneq\typ(\Fs)=\typ(F_1)=\typ(F_2)=\cdots=\typ(\Fw).
\]
\end{thm}

This settles Conjecture~2.3 of \cite{U97} and Problem~12 of the TLCA
list~\cite{TLCA}. Every redex of $M$ is preserved. The types of the
assumptions and the result type may change.

\paragraph{Requiring equal input and output types.}
Consider a closed term $M$ and ask only that the domain and codomain
of its type agree. Write
\[
 \Endo(S)=\{M:\text{for some type }A,\ \vdash_S M:A\to A\}.
\]
We allow free constructor variables in $A$. This small change in the
question distinguishes every pair of orders.

\begin{thm}[Endomorphisms]\label{thm:endo}
For each $r\ge 0$ there is a closed $\beta$-normal term $M_r$ such
that for every finite $i$,
\[
      M_r\in\Endo(F_i) \quad\Longleftrightarrow\quad r<i.
\]
The endomorphism typing at order $r+1$ admits a closed type.
Each $M_r$ is typable in $F_0$. In particular,
\[
 \Endo(F_0)\subsetneq\Endo(F_1)\subsetneq\Endo(F_2)
       \subsetneq\cdots,\qquad
 \Endo(\Fw)=\bigcup_{i<\omega}\Endo(F_i).
\]
\end{thm}

The first witness above order one is short. Put
$\Dt=\lambda f x.f(fx)$, $\K=\lambda x y.x$ and take
\begin{equation}\label{eq:Mone}
 M_1=\lambda z f k.\,k\,(z\Dt)\,(z(\lambda x.f(fx)))\,(f\K).
\end{equation}
Suppose $M_1$ has type $A\to A$. The first argument $z$ can then
be used at the same type as the function returned by $M_1$.
The two calls of $z$ provide an initial value $\Dt$ and a step
$f\mapsto\lambda x.f(fx)$. Each further step costs just one fixed
constructor substitution. The final call $f\K$ turns iteration
into a sequence of leading abstractions. At order one the heights
of the types grow at most exponentially in the number of steps.
The number of abstractions grows doubly exponentially.
Section~\ref{sec:endo} obtains the higher separations by adding
arguments to the last call.

\paragraph{The cost of finite iteration.}
Write $\num n=\lambda h x.h^n x$ for the Church numeral and
$H_i(N)$ for the least possible maximum height of the normal types
in a derivation of $\vdash_{F_i}N:B$, with $B$ arbitrary.
We give the precise height convention in Section~\ref{sec:typing}.

\begin{thm}[Type height]\label{thm:height}
The term $N_n=\num n M_1$ has $2n+33$ nodes and just one redex.
There is a constant $C$ with $H_2(N_n)\le C$ for all $n$. For
$n\ge 2$,
\[
  2^{2^{n-2}}+2 \ \le\ H_1(N_n)^{5n},
  \qquad H_1(N_n)\ \le\ 16\cdot 2^{2^{n+3}} .
\]
In particular $\log_2\log_2 H_1(N_n)=n+O(\log n)$.
\end{thm}

At order two we use one endomorphism type for every call.
At order one the iterator parameter $h$ must have a nonvacuous
quantifier in its leading prefix as soon as $n\ge 2$.
Section~\ref{sec:cost} shows how the $n$ uses of $h$ impose
a finite version of the iteration in the separation proof. For
the upper bound we give $h$ a type whose successive instances
supply exactly the links of a finite chain.

\paragraph{The issue with sharing.}
Urzyczyn observed that a variable of type $\forall c.c(A,B)$ can be
used at either $A$ or $B$ by choosing a projection
\cite[Section~1.3]{U97}. The converse operation is delicate.
Two derivations of $M:A$ and $M:B$ give no general rule for deriving
$M:\forall c.c(A,B)$. For instance, an abstraction can have many
arrow types, but with $c$ fresh it cannot have type $c(A,B)$.
Thus we need to combine the uses of a variable while retaining
a derivation at its binding site.

Our solution assigns a type $A$ a family of observations
$\obs{A}{p}{t}$ in the target syntax. A value $p$ describes the
behaviour supplied by a term. A test $t$ describes how the term will
be used. An arrow value consists of two operations. Given an input
value $x$ and an output test $t$, it computes an output value
$f^+(x)$ and an input test $f^-(x,t)$. The arrow seen by the
application rule is
\begin{equation}\label{eq:intro}
 \obs{A}{x}{f^-(x,t)}
 \longrightarrow
 \obs{B}{f^+(x)}{t}.
\end{equation}
This is the dependence of witnesses and counter-witnesses in
the Dialectica interpretation, as in the morphisms of de~Paiva's
Dialectica categories~\cite[Chapter~1]{Paiva}.

We combine two \emph{tests} by introducing a fresh coordinate $c$.
The combined test restricts to the two given tests when $c$ is set to
the two projections. An arrow observed at the combined test still
displays the arrow in~\eqref{eq:intro}. At a universal type
$\forall X^\kappa.A$, however, the tests may supply two different
constructors $X_0,X_1$. We must construct a single $X$ varying with
$c$ and then combine tests in the family $A(X)$, which now also varies
with $c$. The construction of such families occupies
Sections~\ref{sec:families}--\ref{sec:universe}.

\paragraph{Background and verification.}
Malecki~\cite{Malecki} proposed an argument via preservation of
solutions to higher-order unification problems under a change of
kinds. The TLCA list records that proof as incorrect~\cite{TLCA}.
Appendix~\ref{sec:matrix} exhibits a system of four equations for
which the proposed change of kinds loses all solutions.
Our collapse proof interprets the constructors in a family of sets.
Two ingredients are the use of modest sets for impredicative
quantification, in the tradition of Hyland~\cite{Hyland}, and the
combination of coordinates with realizability, also found in Uemura's
cubical assemblies~\cite{Uemura}. We give the needed constructions
directly. Our coordinate substitutions are injective on the names
they retain. This restriction lets us combine sections using just
two opposite faces.

Our Lean~4 proof is at
\url{https://github.com/Galuisss/fomega-typability-lean}.
Section~\ref{sec:lean} describes the statements and their verification.

\section{Type assignment}\label{sec:typing}

Write $\ast$ for the ground kind. Kinds and their orders are given by
\[
 \kappa ::= \ast \mid \kappa\Rightarrow\kappa,\qquad
 \ord(\ast)=0,\qquad
 \ord(\kappa\Rightarrow\iota)=
       \max\{\ord(\kappa)+1,\ord(\iota)\}.
\]
Constructors are simply typed $\lambda$-expressions at these kinds
with two further ground constructions. For $A,B:\ast$ and a variable
$X:\kappa$ we have $A\to B:\ast$ and $\forall X^\kappa.A:\ast$.
We call ground constructors types. Constructor equality is generated
by $\beta$-conversion, with bound variables taken up to renaming.
In $F_n$ the order bound $n$ applies to all subconstructors, to the
kinds of quantified variables even in vacuous quantifiers, and to
each instantiating constructor.

We follow the Curry formulation of \cite[Section~2]{U97}. Terms
are variables, applications, and abstractions. A context is a finite
list of distinct term variables with their types. The rules, with
the usual freshness convention for binders, are
\[
 \frac{x:A\in\Gamma}{\Gamma\vdash x:A}
 \qquad
 \frac{\Gamma,x:A\vdash M:B}{\Gamma\vdash\lambda x.M:A\to B}
 \qquad
 \frac{\Gamma\vdash M:A\to B\quad\Gamma\vdash N:A}
      {\Gamma\vdash MN:B}
\]
and
\[
 \frac{\Gamma\vdash M:A}{\Gamma\vdash M:\forall X^\kappa.A}
       \ (X\notin\FV(\Gamma))
 \qquad
 \frac{\Gamma\vdash M:\forall X^\kappa.A\quad C:\kappa}
      {\Gamma\vdash M:A[C/X]} .
\]
We allow conversion of the result type by constructor equality.
All substitutions avoid capture. Urzyczyn writes constructors in
$\beta$-normal form. Normalizing all constructors removes conversion
steps and normalizes the result of each instantiation. Conversely,
each such normalization is available by conversion. Normalization
preserves the order bound. We give a quantitative proof in
Lemma~\ref{lem:pass}. Uniqueness of normal forms follows by the
usual parallel reduction proof for the simply typed $\lambda$-calculus,
with congruence for $\to$ and $\forall$. In $\Fs$ we perform the
projection reductions in the instantiation rule immediately.

\paragraph{Height.}
Count one node for each term variable, application and abstraction.
For the height of a type first normalize its constructors.
A variable applied to a list of arguments counts as one node with
those arguments as children. An arrow has two children, a quantifier
or constructor abstraction one. A leaf has height one. Thus
\[
 \Ht(X A_1\cdots A_k)=1+\max_{1\le j\le k}\Ht(A_j),
 \qquad\max\varnothing=0.
\]
We measure a derivation by the maximum height of the types in its
judgments, including assumptions. For a derivation with empty final
context the same maximum is obtained by considering just the
right-hand sides. Every assumption comes from a domain at an
abstraction, and weakening by constructor variables preserves height.
The measure counts neither the labels on kinds nor the size of a
constructor supplied to instantiation.

\begin{ex}[The first jump]\label{ex:two}
Write $\Dtwo=\Dt$. By Urzyczyn \cite[Lemma~2.2]{U95},
$\Dtwo\Dtwo\K$ has no System~$F$ typing. An $F_1$ typing appears
in \cite[Section~2.3]{U97}. Here is an $\Fs$ typing.
Put $L(A)=b\to A$ and define
\[
\begin{aligned}
 R(r)&=r(b,L^2(b)),\\
 U_0(r,s)&=r(R(s),L(R(s))), & U_1(r,s)&=R(r),\\
 V_i(r,s)&=L^{i+1}(U_i(r,s)) &&(i=0,1).
\end{aligned}
\]
Let $U(c,r,s)=c(U_0(r,s),U_1(r,s))$ and define $V$ in the same way.
Use the types
\[
\begin{aligned}
 X_c&=\forall r\,s.\big(U(c,r,s)\to V(c,r,s)\big),\\
 Y_c&=\forall r\,s.\big(U(c,\pi_0,r)\to V(c,\pi_1,r)\big).
\end{aligned}
\]
A projection in these expressions abbreviates selection of a branch.
Since
\[
 V(c,\pi_0,r)=c(L(R(r)),L^2(b))=U(c,\pi_1,r),
\]
two instantiations of $f:X_c$ give the composite needed for
$\Dtwo:\forall c.(X_c\to Y_c)$. Indeed, the inner occurrence uses
$(\pi_0,r)$ and the outer one uses $(\pi_1,r)$. Now
$Y_{\pi_0}=X_{\pi_1}$, including the vacuous quantifier on $s$.
The outer numeral can therefore use the inner numeral first at
$c=\pi_0$ and then at $c=\pi_1$. This gives
$\Dtwo\Dtwo:X_{\pi_0}\to Y_{\pi_1}$.
Finally $\K:X_{\pi_0}$ since $V_0=L(U_0)$.
\end{ex}

Thus the order in Theorem~\ref{thm:main} is optimal. In fact
each of the three choices in the instantiation rule of $\Fs$ is
essential. Appendix~\ref{sec:jump} shows that removing any one of
them costs the typing of this same term.

\section{Coordinates and finite types}\label{sec:trees}

We introduce countable blocks of names to keep the interfaces of two
derivations the same when they use different numbers of auxiliary
variables. Every observation will be a finite tree. We first give the
precise passage from these trees to ordinary finite judgments.

\subsection{Worlds and substitutions}

A world $W$ is a countably infinite set of names for binary variables.
We work with a fixed small collection of copies of $\N$, using
numberings to identify deleted sets and disjoint sums with copies
of $\N$. Equivalently we can use a single object $\N$ and transport
every construction along the chosen numberings.

A substitution $u:W\to V$ sends each name to a name of $V$ or to an
endpoint $0,1$, distinguished from names. The part mapping to names is
injective. The endpoints stand for the two projections. Write $uv$ for
first applying $u$ and then $v$, leaving endpoints fixed. For $c\in W$
write $\face c i:W\to W-c$ for setting $c$ to $i$, and
$j_c:W-c\to W$ for inclusion. If $u(c)=i$ is an endpoint, then
$u=\face c i(j_c u)$. If $u(c)=d$ is a name, deletion gives
$\bar u:W-c\to V-d$ with
\begin{equation}\label{eq:faces}
 \face c i\bar u=u\face d i,\qquad \bar u j_d=j_c u.
\end{equation}
Indeed no other name maps to $d$. Deletion commutes with composition
whenever the distinguished name survives both substitutions.

Fix a countable block $J$ with positions numbered from zero. Write
$\wk:W\to W+J$ for inclusion and $u^+=u+\id_J$. The notation $x\wk$
will mean weakening along this inclusion. Use distinct copies of $J$
at nested occurrences.

\subsection{Observations and their truncations}

Let $\Tr(W)$ consist of the finite trees
\[
 b,\qquad c(R,S),\qquad R\to S,\qquad [J]T ,
\]
where $c\in W$, $R,S\in\Tr(W)$ and $T\in\Tr(W+J)$.
Substitution acts by mapping labels, selecting the indicated subtree
at an endpoint, and using $u^+$ under a block. For example,
$([J]T)u=[J](T u^+)$. This is an action by structural induction.
Bound occurrences refer to positions in their blocks. In particular
tree equality retains the order of every block.

An assignment $\nu$ gives each coordinate of $W$ a binary variable or
a projection. Write $T[k,\nu]$ for the following ordinary type.
Read labels using $\nu$, performing projections, and at each $[J]$
introduce $k$ fresh binary variables for the first $k$ positions.
Bind them by universal quantifiers in a fixed order. Assign $\pi_0$
to any remaining positions. This convention defines the type even for
small $k$. All fresh names need only avoid the finitely many names in
use. The finite tree mentions only finitely many positions, so above
some bound no remaining position is read. Direct induction gives
\begin{equation}\label{eq:tree-eval}
 (Tu)[k,\nu]=T[k,u\nu],
\end{equation}
where $u\nu$ evaluates the names left by $u$ according to $\nu$.

\begin{defn}
For a term context $G$ labelled by trees in $\Tr(W)$, write
$G\Vdash M:T$ if for some $k_0$, for all $k\ge k_0$ and all
assignments $\nu$ on $W$,
\[
 G[k,\nu]\vdash_{\Fs} M:T[k,\nu].
\]
\end{defn}

The variable, abstraction and application rules hold for $\Vdash$,
taking the maximum of the finitely many thresholds. We can also
replace $G$ by a context $H$ on the same variables whenever
$H\Vdash x:G(x)$ for each $x$. At each sufficiently large $k$, insert
the corresponding variable derivations into the original derivation.
Rename eigenvariables first to keep generalization valid.

\begin{lem}[Block rules]\label{lem:block}
The following rules hold.
\begin{enumerate}
\item If $G\Vdash M:T$ then $Gu\Vdash M:Tu$.
\item If $G\wk\Vdash M:T$ then $G\Vdash M:[J]T$.
If $G\Vdash M:[J](R\wk)$ then $G\Vdash M:R$.
\item Suppose $v:W\to V$ and $u:W+J\to V+J$ satisfy
$\wk u=v\wk$. Then
\[
  G\Vdash M:[J]T \quad\Longrightarrow\quad
  Gv\Vdash M:[J](Tu).
\]
\end{enumerate}
\end{lem}

\begin{proof}
The first rule follows from~\eqref{eq:tree-eval}. For the second,
evaluate the premise with fresh variables in the first $k$ new
positions. They are absent from the weakened context. Generalize
them in the prescribed order. A vacuous block can be removed by
$k$ projection instantiations.

For the third rule, enlarge the threshold to cover every position
of the outer $J$ used in $T$ and every new position to which one of
these is sent. Given $\nu$ on $V$, use $v\nu$ on $W$. Open all $k$
outer quantifiers. For an old position mapped to an endpoint, supply
the corresponding projection. For one mapped to a name in $V$, supply
its value under $\nu$. For one mapped into the new $J$, supply the
corresponding fresh variable. Supply $\pi_0$ at unused positions.
Since $\wk u=v\wk$, these operations change no external assumption.
By~\eqref{eq:tree-eval} the resulting type is the required block body.
Generalize the $k$ fresh variables, including unused ones. All
reordering here takes place at the outer block.
\end{proof}

\section{Realized families and gluing}\label{sec:families}

The interpretation of $\forall X^\kappa.A$ will use a product and a
sum indexed by all interpretations of kind $\kappa$. The challenge
is to keep the result in the same set of types over which we quantify.
We use a fixed set of realizers. The two families belonging to a type
will have the property that a realizer determines at most one point in
each fibre. The set of types itself can have many elements sharing
a realizer.

\subsection{A combinatory algebra}

We describe the algebra explicitly to specify the uniformity required
below. Use a list-based variant of graph-model application
\cite[Definition~31]{Berline}. Let $\tok$ be the set of finite tokens generated by
\[
 \operatorname{atom}(a),\quad E(s,t),\quad
 \operatorname{left}(t),\quad \operatorname{right}(t),
\]
where $t$ is a token, $s$ is a finite list of tokens, and the data $a$
range over a tagged union of natural numbers, Booleans, substitutions
and finite trees. World information is included in the data as needed.
Let $\code=\mathcal P(\tok)$ and define
\[
 PQ=\{t:\exists s.\ E(s,t)\in P,\ \bar s\subseteq Q\},
\]
where $\bar s$ is the set of entries of $s$. Application associates
to the left. Write $\run a=\{\operatorname{atom}(a)\}$.

\begin{lem}\label{lem:algebra}
The algebra $\code$ admits abstraction of expressions built from
constants, variables, and application. It has pairing with both
projections. For every function $h$ from the data to $\code$ there
is $H\in\code$ with $H\run a=h(a)$.
\end{lem}

\begin{proof}
Take the two elements
\[
 \begin{aligned}
 \mathbf K&=\{E(s,E(t,a)):a\in\bar s\},\\
 \mathbf S&=\{E(s,E(t,E(u,a))):
                    a\in(\bar s\,\bar u)(\bar t\,\bar u)\}.
 \end{aligned}
\]
They satisfy $\mathbf K P Q=P$ and
$\mathbf S P Q R=P R(Q R)$. For the second equation, inclusion from
left to right is monotonicity of application. In the reverse direction
a token in $P R(Q R)$ uses one edge in $P$, finitely many tokens
in $R$, and finitely many tokens in $Q R$. For each of the last ones
take a witnessing edge in $Q$ and its finite list of inputs from $R$.
The three resulting finite sets, enumerated by $s,t,u$, give the
required edge in $\mathbf S$. The usual recursion abstracts $x$ by
$\mathbf S\mathbf K\mathbf K$ on $x$, by $\mathbf K P$ on a constant
$P$, and by applying $\mathbf S$ to the two abstractions on an
application.

Pair $P,Q$ by taking the left copies of $P$ and the right copies of
$Q$. This operation is represented by the edges $E(s,E(t,a))$ for
$a$ in the pair of $\bar s,\bar t$. Edges
$E([\operatorname{left}(a)],a)$ give the first projection, and the
right tags give the second. Finally take
$H=\{E([\operatorname{atom}(a)],t):t\in h(a)\}$.
\end{proof}

\subsection{Families over a world}

An \emph{assembly} is a set with a nonempty set $|x|\subseteq\code$
for each point $x$. We say $P$ realizes $x$ if $P\in|x|$.
A map $f$ is \emph{tracked} by $F\in\code$ if
$FP\in|f(x)|$ whenever $P\in|x|$. Use successive applications for
more than one argument. An assembly is \emph{modest} if
$|x|\cap|y|\ne\varnothing$ implies $x=y$. Data are modest, with
$\run a$ the unique realizer of $a$. We realize a pair by codes whose
two projections realize the respective components.

In a family, tracking is uniform in the indices. Use the chosen
numberings of Section~\ref{sec:trees} to work over a single copy
of $\N$ when coding operations. Thus the identity, weakenings and
deletions are available as data. The tracker of an operation
depending on $u,x$ takes $\run u$ and an arbitrary realizer of $x$. The following convention will be used
throughout. An operation given by composing tracked maps, pairing,
and operating on data has a tracker. We may also make trackers that
return trackers, by abstracting the remaining arguments using
Lemma~\ref{lem:algebra}. Case distinctions on data, such as the
value of a substitution at a coordinate, are allowed. No operation
on arbitrary realizers other than the represented operations is
implicit in this convention.

\begin{defn}\label{def:family}
A family $X$ over $W$ assigns an assembly $X(u)$ to each $u:W\to V$.
For $v:V\to Z$ it has an action $x\mapsto xv$ from $X(u)$ to
$X(uv)$, with $x\id=x$ and $(xv)w=x(vw)$. We require a point in
each fibre, preserved by the action, and the following gluing operation.
For every $u:W\to V$ and $c\in V$ we have
\[
   g^X_{u,c}: X(u\face c0)\times X(u\face c1)\longrightarrow X(u).
\]
Suppressing $X,u$ where unambiguous, we require
\begin{align}
  \gl c{x_0}{x_1}\face c i &= x_i, \label{eq:end}\\
  \gl c{x_0}{x_1}v &= \gl d{x_0\bar v}{x_1\bar v}
                     &&\text{if }v(c)=d\text{ is a name}.
                     \label{eq:glue}
\end{align}
The action, chosen points and gluing operations must each be
uniformly tracked. For instance, the gluing tracker $G$ must satisfy
\[
 G\run u\run c\,p_0\,p_1\in
    |g^X_{u,c}(x_0,x_1)|\qquad(p_i\in |x_i|).
\]
A map of families is a uniformly tracked family of
maps commuting with the actions.
\end{defn}

In particular, $c$ can be the image of a coordinate already in $W$.
This is the case needed for a test at a type which itself varies with
$c$. The two equations concern one gluing direction at a time.
For example, $\Tr$ has point $b$ and gluing $c(T_0 j_c,T_1 j_c)$.
Two successive gluings of trees in different directions can give
different syntax.

We write $\res Xu$ for pullback, with $(\res Xu)(v)=X(uv)$, using
the same operations at the indicated indices. A family independent
of the base is given by assemblies on all worlds with the same
structure, and is read over $W$ by evaluating at the codomain of
each $u$.

\subsection{Dependent sums and products}

Suppose $X$ is over $W$. For each $u:W\to V$, $x\in X(u)$, let
$Y_{u,x}$ be a family over $V$ with
\begin{equation}\label{eq:dep}
  Y_{uv,xv}=\res{Y_{u,x}}v.
\end{equation}
The trackers of its operations are obtained uniformly from the data
$u$ and a realizer of $x$. We write $Y_x$ when $u$ is understood.

\enlargethispage{\baselineskip}
\begin{lem}\label{lem:pi}
The families $\sum_{x:X}Y_x$ and $\prod_{x:X}Y_x$ have the
following points at $u:W\to V$.
\begin{enumerate}
\item A sum point is a pair $(x,y)$ with $x\in X(u)$ and
$y\in Y_{u,x}(\id_V)$.
\item A product point is a uniformly tracked section $f$ assigning
\[
   f_v(x)\in Y_{uv,x}(\id_Z)
       \quad(v:V\to Z,\ x\in X(uv))
\]
such that $f_v(x)w=f_{vw}(xw)$. Its realizers are all trackers
taking $\run v$ and a realizer of $x$ to a realizer of $f_v(x)$.
\end{enumerate}
If every $Y_x$ is modest in each fibre then so is the product, for
arbitrary $X$.
\end{lem}

\begin{proof}
In the sum the action and chosen points are componentwise.
Given two face points $(x_i,y_i)$, form $x=\gl c{x_0}{x_1}$
and then $y=\gl c{y_0}{y_1}$ in $Y_{u,x}$ at the identity.
The inputs to this second gluing have the right fibres
by~\eqref{eq:end} and~\eqref{eq:dep}. Equations~\eqref{eq:end}
and~\eqref{eq:glue} follow first in $X$ and then in $Y_{u,x}$.
One can obtain the tracker needed for the second gluing from the
realizer of the first result.

For a product, act by precomposition, so $(fv)_w(x)=f_{vw}(x)$.
The chosen section returns the chosen point in each target.
Suppose $f_0,f_1$ are sections on the two faces at $c$. To define
$f=\gl c{f_0}{f_1}$ evaluate at $v:V\to Z$ and $x\in X(uv)$.
If $v(c)=i$ is an endpoint, set $f_v(x)=(f_i)_{j_c v}(x)$.
If $v(c)=d$ is a coordinate, set
\begin{equation}\label{eq:section}
 f_v(x)=g^{Y_{uv,x}}_{\id_Z,d}\big(
    (f_0)_{\bar v}(x\face d0),\
    (f_1)_{\bar v}(x\face d1)\big).
\end{equation}
The face identity~\eqref{eq:faces} types the two arguments.
If a subsequent $w$ retains $d$, apply~\eqref{eq:glue} in $Y_{uv,x}$
and use $\overline{vw}=\bar v\bar w$ and the section laws for $f_i$.
If $w(d)=i$, write $w=\face d i(j_d w)$. Equation~\eqref{eq:end}
selects the $i$th argument. The section law and
$\bar v j_d=j_c v$ give $(f_i)_{j_c v w}(xw)$. When $v(c)$ was
already an endpoint, the section law is immediate from that of $f_i$.
This proves naturality in the argument world.

To check the faces of the section, take any $w:V-c\to Z$ and
$x\in X(u\face c i w)$. The endpoint clause gives
\[
 (f\face c i)_w(x)=f_{\face c i w}(x)
     =(f_i)_{j_c\face c i w}(x)=(f_i)_w(x).
\]
To check~\eqref{eq:glue} for sections, evaluate both sides at an
additional substitution and an argument. The endpoint cases agree
by~\eqref{eq:faces}, and the surviving-coordinate cases use the same
two arguments in~\eqref{eq:section} by composition of deletions.
The tracker for~\eqref{eq:section} computes $v(c)$, restricts the
argument using the action of $X$, calls the two supplied trackers and
uses the gluing tracker of the target. In the endpoint case only the
selected tracker is called. Abstracting $v,x$ gives a tracker of the
new section uniformly. Finally, two sections with a common tracker
give results with a common realizer on every input. Modesty of the
targets gives pointwise equality.
\end{proof}

We write $X\Rightarrow Y$ for the product with
$Y_{u,x}=\res Yu$. Evaluation at the identity is tracked by
applying a section tracker to the identity and the argument realizer.

\subsection{Modest reflection}\label{sec:reflection}

\begin{lem}\label{lem:mod}
Every family $X$ has a modest reflection $\modest X$.
A tracked map into a modest family factors uniquely through it.
\end{lem}

\begin{proof}
In each fibre take the equivalence relation generated by sharing
a realizer. Give an equivalence class the union of the realizer sets
of its members. Distinct classes have disjoint sets. An operation
preserves the generating relation in each argument separately,
by using the same realizer of that argument and keeping the others
fixed. Thus actions and gluings descend to classes, with the same
trackers, and the equations on classes follow from those on
representatives. A tracked map into a modest family is constant along
every chain of the generating relation. This gives the stated
factorization, again with the same tracker.
\end{proof}

For size and substitution we fix one convention. Represent the points
of each modest assembly by their nonempty, pairwise disjoint subsets
of $\code$, equivalently by the classes of a partial equivalence
relation on $\code$. This replaces every modest fibre by a specified
copy with unchanged realizers. The constructions above commute with
pullback on the nose. For example, after pullback along $k$, the
section condition at $u$ uses exactly the arguments $v,x$ with
$x\in X(kuv)$. The set of all trackers on these arguments is the
same whether pullback occurs before or after forming the product.
The earlier parameters are fixed in the tracker, outside its argument
list. We use ordinary pair and function notation for the specified
copies.

\section{An interpretation of kinds}\label{sec:universe}

\subsection{The ground kind}

At a world $W$, a point $A$ of $\U_\ast(W)$ consists of two modest
families $P_A,N_A^0$ over $W$ and a map of families
\[
   r_A:P_A\times N_A^0\longrightarrow\Tr .
\]
Thus $r_A(u,p,t)$ is a tree at $V$ for $u:W\to V$,
$p\in P_A(u)$ and $t\in N_A^0(u)$. We call $p$ a value and $t$ a
test before binding. Section~\ref{sec:private} will add a block to
every test. A realizer of $A$ is a tuple of trackers for the
actions, points and gluings of both families and for $r_A$.
The data of $A$ determine equality, independently of a choice of
trackers. A single tuple can realize several $A$'s.

This is a set. Indeed each fibre of either family is a collection of
subsets of the fixed set $\code$, by the convention of
Section~\ref{sec:reflection}. All the structure maps and their domains
can therefore be specified by tables indexed by sets. Realizability
is a condition on such tables. The trackers need only operate on
valid inputs, so they need no access to the tables themselves.

The action $Au$ is pullback of both families and the map $r_A$.
This is tracked by precomposing the indices in their trackers.
Take the chosen type to have constant singleton families, with every
code realizing their unique point, and constant tree $b$.

\begin{lem}[Gluing types]\label{lem:typeglue}
The assemblies $\U_\ast(W)$ form a family.
\end{lem}

\begin{proof}
We construct $A=\gl c{A_0}{A_1}$ over $W$ from types $A_i$ over
$W-c$. For $u:W\to V$ put $w=j_c u$. Use the following prescription
for both $X=P$ and $X=N^0$.
\[
 X_A(u)=
 \begin{cases}
   X_{A_i}(w) & \text{if }u(c)=i\text{ is an endpoint},\\
   X_{A_0}(w)\times X_{A_1}(w) & \text{if }u(c)=d\text{ is a name}.
 \end{cases}
\]
These fibres are modest. At an endpoint use $r_{A_i}(w,-,-)$.
In the second case set
\begin{equation}\label{eq:typeglue}
 r_A(u,p,t)=
 d\big(r_{A_0}(w,p_0,t_0),r_{A_1}(w,p_1,t_1)\big).
\end{equation}
Chosen points are taken componentwise. On a further substitution $v$
act in the available components, retaining just the $i$th component
if $u(c)=d$ and $v(d)=i$. This is an action since once a component
has been selected it remains selected. The same case distinction
gives naturality of~\eqref{eq:typeglue} by the substitution rule for
a tree labelled by $d$.

We must give $X_A$ its own gluing at each $u$ in \emph{every}
direction $e\in V$. At an endpoint use the selected family.
When $u(c)=d$ and $e\ne d$, glue componentwise. In the remaining
case $e=d$, the two inputs are
$x_i\in X_{A_i}(w\face d i)$. Put
\begin{equation}\label{eq:axis}
  g^{X_A}_{u,d}(x_0,x_1)=(x_0 j_d,x_1 j_d).
\end{equation}
The image of $w$ avoids $d$, so $w\face d i j_d=w$ and both components
have the required types.

Taking the $i$th face of~\eqref{eq:axis} selects the $i$th component
and cancels its weakening. If $v(d)=d'$ is a name,
$j_d v=\bar v j_{d'}$ proves~\eqref{eq:glue} for this gluing.
For gluing along $e\ne d$, the face law is componentwise. A
substitution retaining $e$ either retains both coordinates with
distinct images, or selects a component by setting $d$ to an
endpoint. In either case~\eqref{eq:glue} follows in each surviving
component. All operations just defined are tracked uniformly in
$c,A_0,A_1$ by the indicated choices on data, projections and calls
to the corresponding operations of $A_i$.

Finally the formulas give equalities of types
\[
 Au=
 \begin{cases}
   A_i(j_c u) & \text{if }u(c)=i,\\
   \gl d{A_0\bar u}{A_1\bar u} & \text{if }u(c)=d.
 \end{cases}
\]
Indeed, at any further $v$, the second line uses $v(d)$ and the
indices $\bar u j_d v=j_c u v$, precisely those in the construction
at $uv$. This identifies the operations as well as the fibres.
Taking $u=\face c i$ gives $A\face c i=A_i$, and the second line
is~\eqref{eq:glue} for $\U_\ast$.
\end{proof}

\subsection{Higher kinds}

Define $\U_{\kappa\Rightarrow\iota}$ recursively as the exponential
$\U_\kappa\Rightarrow\U_\iota$ of Lemma~\ref{lem:pi}. At $W$ this
means the assembly of sections starting at $W$, with action by
precomposition. Each stage uses sets of functions on sets. In
particular all kinds have chosen points and gluing. For a section
$B$ and a point $X$ write $B_X$ or $B(X)$ for evaluation at the
identity. Then
\begin{equation}\label{eq:eval}
  (B_X)u=(Bu)_{Xu}.
\end{equation}

\subsection{Binding the coordinates of a test}\label{sec:private}

For $A\in\U_\ast(W)$ define a family $N_A$ over $W$ and an
observation $O_A:P_A\times N_A\to\Tr$ by
\begin{equation}\label{eq:observe}
 N_A(u)=N_A^0(u\wk),\qquad
 O_A(u,p,t)=[J]\,r_A(u\wk,p\wk,t).
\end{equation}
A test now has a private block $J$. Its action along $v$ uses $v^+$
in $N_A^0$. Glue along an external coordinate $c$ using gluing
in $N_A^0$ along the same coordinate, identifying
$(V+J)-c$ with $(V-c)+J$. The equations for the action and gluing
hold because adjoining $\id_J$ preserves composition, faces and
deletion at external coordinates. This gives a modest family, with
points from $N_A^0$. Naturality of the observation follows from
$\wk v^+=v\wk$ and naturality of $r_A$. Both constructions are
tracked and commute with pullback.

We generally calculate at the identity, writing $P_A,N_A$ also for
their current fibres and $\obs A p t$ for the observation. At a
future world all parameters are first pulled back. The following
three operations explain the role of the outer block.

\begin{lem}[Operations on tests]\label{lem:tests}
The following operations are natural in the world and uniformly
tracked in $A$ and their inputs. For any $p\in P_A$ they have the
indicated effects on judgments.
\begin{enumerate}
\item For $s\in N_A^0$ there is $\widehat s\in N_A$ with
\[
 G\Vdash M:\obs A p{\widehat s}
       \quad\Longrightarrow\quad G\Vdash M:r_A(\id,p,s).
\]
\item For $t_0,t_1\in N_A$ there is $t_0\sqcup t_1\in N_A$ with
\begin{equation}\label{eq:two-tests}
 G\Vdash M:\obs A p{t_0\sqcup t_1}
       \quad\Longrightarrow\quad G\Vdash M:\obs A p{t_i}
       \qquad(i=0,1).
\end{equation}
\item For $t\in N_{A\wk}$ at $W+J_0$ there is $\hide(t)\in N_A$
at $W$ with
\begin{equation}\label{eq:hide}
 G\Vdash M:\obs A p{\hide(t)}
       \quad\Longrightarrow\quad
 G\wk\Vdash M:\obs{A\wk}{p\wk}{t}.
\end{equation}
\end{enumerate}
\end{lem}

\begin{proof}
First take $\widehat s=s\wk$. By naturality the observation is
$[J](r_A(\id,p,s)\wk)$, so the vacuous block rule applies.

For the second operation split the private block into its first
position $c$ and a tail identified with $J$ in order. Glue the two
points in $N_A^0$ along $c$ to obtain $t_0\sqcup t_1$. Let $u_i$
fix $W$, set $c$ to $i$ and send the tail onto $J$ in order. The
glued test acted on by $u_i$ is $t_i$, and $p\wk$ is unchanged.
By naturality of $r_A$, applying $u_i$ to the body of the observation
gives the body for $t_i$. Lemma~\ref{lem:block}(3) with $v=\id$
now gives~\eqref{eq:two-tests}.

For the third operation, $t$ is a point of the family $N_A^0$ over
$W+J_0+J_1$, where $J_1$ is its private block. Use a fixed bijection
$h:W+J_0+J_1\to W+J$ which fixes $W$ and interleaves the two
blocks. Put $\hide(t)=th$. Lemma~\ref{lem:block}(3) with $v=\wk$
and $u=h^{-1}$ reopens the outer block. Its body is the required
one by naturality of $r_A$ and $hh^{-1}=\id$.

These operations use only actions, gluing, and fixed maps on block
positions. The latter commute with substitutions on $W$, giving
naturality by~\eqref{eq:glue} and the action laws.
\end{proof}

\section{Interpreting constructors}\label{sec:constructors}

We now give the two operations that make ground constructors into
types. Each formula is used at every future world, with indices
suppressed as in~\eqref{eq:observe}.

\subsection{Arrows}

For $A,B\in\U_\ast(W)$ put
\begin{align}
 P_{A\to B}
   &=(P_A\Rightarrow P_B)\times
          ((P_A\times N_B)\Rightarrow N_A), \nonumber\\
 N^0_{A\to B}&=P_A\times N_B, \nonumber\\
 r_{A\to B}(\id,f,(x,t))
   &=\obs A x{f^-(x,t)}\to\obs B{f^+(x)}t ,
   \qquad f=(f^+,f^-). \label{eq:arrow}
\end{align}
Both families are modest by Lemma~\ref{lem:pi} and modesty of pairs.
Evaluation of the sections and construction of an arrow tree are
tracked. Naturality of~\eqref{eq:arrow} follows from naturality of
evaluation and of both observations. Each of the two subtrees has
its own outer block. The additional block in $O_{A\to B}$ will bind
the coordinates shared by the two sides of the arrow.

\subsection{Quantification}

Let $B$ be a point of $\U_\kappa\Rightarrow\U_\ast$ at $W$.
For $C=\forall X^\kappa.B_X$ put
\begin{align}
 P_C &= \prod_{X:\U_\kappa} P_{B_X}, &
 N_C^0 &= \modest\Big(\sum_{X:\U_\kappa}N_{B_X}\Big),
 \label{eq:all}\\
 r_C(\id,p,\run{X,t}) &= \obs{B_X}{p(X)}t . \label{eq:allread}
\end{align}
Here $\run{X,t}$ denotes the reflection class of the pair $(X,t)$.
In the fibre at $u$, the index $X$ ranges over the points of its
kind at the codomain of $u$ and the body is $(Bu)_X$.

Equation~\eqref{eq:eval} gives the required dependence
\eqref{eq:dep} for both families. Their trackers are obtained by
evaluating $B$ and taking the corresponding structure trackers.
Lemma~\ref{lem:pi} makes $P_C$ modest, even though $\U_\kappa$
need not be modest. Lemma~\ref{lem:mod} makes $N_C^0$ modest.
To see that~\eqref{eq:allread} is well defined, fix $p$ and any
realizer of $p$. Given a realizer of the pair $(X,t)$ one can obtain
realizers of $B_X$, $p(X)$ and $t$ and so the unique data code of
the tree on the right. Representatives sharing a realizer give
the same tree. This proves equality along the generating chains of
the reflection, and the same tracker works for every representative.
Naturality follows on representatives from~\eqref{eq:eval}.

In particular, to glue two tests before binding, first glue their
chosen constructors $X_0,X_1$ to obtain $X$. In $N_{B_X}$ glue
the two remaining tests in the very same direction. Its two face
families are exactly $N_{B_{X_i}}$. This uses the naturality of $B$.
We do not require $B$ to preserve gluings. On the value side,
formula~\eqref{eq:section} allows the argument $X$ of a section to
depend on the gluing coordinate.

\begin{ex}\label{ex:id}
Consider the identity at $C=\forall X^\ast.X\to X$. Take the value
$p$ which at every $X$ returns $f^+(x)=x$, $f^-(x,t)=t$.
Let $D$ be the chosen ground type with constant tree $b$.
Make two tests of $C$ by choosing $D$ and $D\to D$, respectively,
using the chosen tests at the two instances and lifting the resulting
pairs by Lemma~\ref{lem:tests}(1). Merge them using
Lemma~\ref{lem:tests}(2), with first private coordinate $c$.
The resulting observation is
\[
 [J_0][J_1]\,(R_c\to R_c),\qquad
 R_c=[J_2]\,c\big(b,([J]b\to[J]b)\big).
\]
Indeed the constructor chosen by the merged test is the gluing of
$D$ and $D\to D$ along $c$ in $J_0$. Formula~\eqref{eq:typeglue}
puts $c$ at the root of its reading. The arrow in the body of $C$
is still introduced by the ordinary abstraction rule, with both of
its sides depending on the same $c$.
\end{ex}

\subsection{Constructor substitution}

\begin{lem}\label{lem:interp}
A constructor $L:\kappa$ in an environment $\rho$ of points of
the declared kinds has an interpretation $\den L_\rho$ in
$\U_\kappa$. The interpretation is tracked uniformly in $\rho$,
is natural in the world, and satisfies
\[
 \den{L[H/X]}_\rho
     =\den L_{\rho[X\mapsto\den H_\rho]} .
\]
It respects constructor conversion.
\end{lem}

\begin{proof}
Variables are interpreted by lookup and applications by evaluation.
For $\lambda X.L$ use the section
\[
 (u,Y)\longmapsto\den L_{(\rho u)[X\mapsto Y]},
\]
where $\rho u$ acts on each entry of $\rho$. For a universal type
form the analogous section for its body and use~\eqref{eq:all}
and~\eqref{eq:allread}. Interpret arrows by~\eqref{eq:arrow}.

By induction, the section in either binding case satisfies the section
law by naturality of the body. Its tracker is obtained by fixing the
realizers of $\rho$ in the tracker that acts on them along $u$ and
interprets the body at the extended environment. For the ground
constructions all the structure trackers are obtained uniformly from
those of the parameters by Lemmas~\ref{lem:pi} and~\ref{lem:mod}
and the formulas above. They give elements of $\U_\ast$ because the
resulting families are modest. These constructions commute with
pullback by the convention of Section~\ref{sec:reflection} and
equation~\eqref{eq:observe}. This proves naturality at each step.

The substitution identity follows by induction on $L$. Under a
binder use the identity at each $(u,Y)$, using
$\den H_{\rho u}=(\den H_\rho)u$ for the substituted entry.
Evaluation of the section for a constructor abstraction at the
identity now gives the $\beta$ equation. Congruence follows from
the definitions.
\end{proof}

\section{From a derivation to a typing}\label{sec:fundamental}

Fix a derivation in $\Fw$. Rename the eigenvariables of universal
introductions to be fresh and local to their premises. Give values
of the corresponding kinds to all remaining free constructor
variables of the derivation, including any occurring only in
intermediate types or in instantiations. Denote this environment by
$\rho$ and use type letters also for their interpretations under
$\rho$.

For a context $\Gamma$ let $P_\Gamma$ and $N_\Gamma$ be the finite
products of the families for its entries, with singleton empty
products. For $p\in P_\Gamma$ and $s\in N_\Gamma$ write
\[
 G_\Gamma(p,s)=
    \big(z:\obs{\Gamma(z)}{p_z}{s_z}\big)_{z\in\dom\Gamma}.
\]
This has the same term variables, in the same order, as $\Gamma$.
Apply $\sqcup$ and $\hide$ componentwise to context tests.
By the variable rule and Lemma~\ref{lem:tests}, a context
$G_\Gamma(p,s_0\sqcup s_1)$ supplies the declarations of either
$G_\Gamma(p,s_i)$. Likewise $G_\Gamma(p,\hide(s))\wk$ supplies those
of $G_{\Gamma\wk}(p\wk,s)$, where $\Gamma\wk$ denotes the types
interpreted at $\rho\wk$. In each case we may change contexts in
a judgment as explained before Lemma~\ref{lem:block}.

\begin{lem}[Fundamental lemma]\label{lem:fund}
Every derivation of $\Gamma\vdash_{\Fw}M:A$ gives maps
\[
 F^+:P_\Gamma\longrightarrow P_A,\qquad
 F^-:P_\Gamma\times N_A\longrightarrow N_\Gamma
\]
in every world, natural under simultaneous substitution in $\rho$
and the inputs, and tracked uniformly in these parameters. For all
$p\in P_\Gamma$ and $t\in N_A$,
\begin{equation}\label{eq:fund}
 G_\Gamma(p,F^-(p,t))\Vdash M:\obs A{F^+(p)}t .
\end{equation}
\end{lem}

\begin{proof}
We argue by induction on the derivation. The threshold
in~\eqref{eq:fund} may depend on $\rho,p,t$. We need uniform trackers
for the two maps, while each judgment will use only finitely many
premise judgments.

\paragraph{Variable.}
For $M=z$, return $p_z$ and give back $t$ in position $z$ and the
chosen tests in every other position. This gives~\eqref{eq:fund}
by the variable rule.

\paragraph{Application.}
Suppose the two premises type $L:A\to B$ and $M:A$ with maps
$F^\pm$ and $H^\pm$. Put $f=F^+(p)$ and $x=H^+(p)$.
For the conclusion $LM:B$ use
\[
  p\longmapsto f^+(x),\qquad
  (p,t)\longmapsto
  F^-(p,\widehat{(x,t)})\sqcup H^-(p,f^-(x,t)).
\]
Here $(x,t)$ is a test before binding for the arrow. With the merged
context we can use both induction hypotheses. The first, after
removing a vacuous block by Lemma~\ref{lem:tests}(1), gives $L$ the
type
\[
  \obs A x{f^-(x,t)}\to\obs B{f^+(x)}t
\]
by~\eqref{eq:arrow}. The second gives $M$ exactly its domain.
Application proves~\eqref{eq:fund}.

\paragraph{Abstraction.}
Write $F^\pm$ for the maps of the premise
$\Gamma,y:A\vdash M:B$. Split its negative output as
$(F^-_\Gamma,F^-_y)$. From $p$ form the arrow value $f$ whose
sections at $u$ are
\begin{equation}\label{eq:lambda}
 f^+_u(x)=F^+(pu,x),\qquad
 f^-_u(x,t)=F^-_y((pu,x),t).
\end{equation}
The right sides use the premise maps at $\rho u$. Their naturality
gives the section laws. A test of the arrow at $W$ is already a pair
$(x,t)$ at $W+J$ with $x\in P_{A\wk}$ and $t\in N_{B\wk}$.
Return the context test
\[
 \hide(s),\qquad s=F^-_\Gamma((p\wk,x),t).
\]
Set $G=G_\Gamma(p,\hide(s))$. At $W+J$ use the induction hypothesis
with $(p\wk,x),t$ and replace its outer declarations using
\eqref{eq:hide}. This yields
\[
 G\wk,\ y:\obs{A\wk}x{f^-_{\wk}(x,t)}
       \Vdash M:\obs{B\wk}{f^+_{\wk}(x)}t.
\]
Abstract $y$. By~\eqref{eq:arrow} the resulting arrow is the body
of $\obs{A\to B}f{(x,t)}$. Since $G$ comes from $W$, the block
introduction of Lemma~\ref{lem:block}(2) now gives the desired
judgment for $\lambda y.M$.

\paragraph{Universal introduction.}
Let $B_X$ be the body interpreted with the eigenvariable assigned
$X$, and let $F_X^\pm$ be the premise maps. The side condition on
generalization gives the same $P_\Gamma,N_\Gamma$ for all $X$.
The positive output for $C=\forall X^\kappa.B_X$ is the section
\[
 q_u(X)=F_X^+(pu)
\]
at the environment $\rho u$ extended by $X$. It is a section by
naturality in this extended environment.

A test of $C$ at $W$ is a reflection class at $W+J$. For a
representative $(X,t)$ return
\begin{equation}\label{eq:gen}
 \hide(s),\qquad s=F_X^-(p\wk,t).
\end{equation}
To see that this is independent of the representative, fix realizers
of $\rho$ and $p$. A common realizer of two pairs gives a common
realizer of their outputs by the uniform tracker for the premise and
for $\hide$. These outputs belong to the same modest $N_\Gamma$.
Thus~\eqref{eq:gen} agrees along every chain in the reflection and
its tracker works on the class. Naturality follows on representatives.

For $G=G_\Gamma(p,\hide(s))$, the induction hypothesis and
\eqref{eq:hide} give at $W+J$
\[
 G\wk\Vdash M:\obs{B_X}{q_{\wk}(X)}t .
\]
By~\eqref{eq:allread} this is precisely the body of the required
observation at $C$. Introduce the block as in the abstraction case.

\paragraph{Universal elimination.}
Let $F^\pm$ be the maps for the premise at $C=\forall X^\kappa.B_X$.
Let $Y$ interpret the instantiating constructor. Use
\[
 p\longmapsto F^+(p)(Y),\qquad
 (p,t)\longmapsto F^-(p,\widehat{\run{Y,t}}).
\]
Remove the vacuous block.
By~\eqref{eq:allread} this leaves
$\obs{B_Y}{F^+(p)(Y)}t$, the required tree by
Lemma~\ref{lem:interp}.

\paragraph{Conversion and uniformity.}
Conversion preserves the interpreted type by Lemma~\ref{lem:interp},
so we use the same maps. In every case the displayed definitions
commute with substitution by the induction hypotheses, naturality
of evaluation and Lemma~\ref{lem:tests}. Trackers for the sections
in~\eqref{eq:lambda} and universal introduction are obtained by
fixing realizers of $\rho,p$ and abstracting the future substitution
and arguments. The other operations use only composition, pairing,
projections, chosen points, evaluation, the constructor interpretation
and the three operations on tests. The quotient in~\eqref{eq:gen}
uses the tracker on pairs directly. This proves the required
uniformity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix a world $W$. Give every free constructor variable its chosen
point and take the chosen $p\in P_\Gamma$ and $t\in N_A$. Apply
Lemma~\ref{lem:fund}. Take any $k$ at or above the threshold of the
resulting judgment and assign $\pi_0$ to every external coordinate.
All blocks now denote finite strings of binary quantifiers. This
gives an ordinary $\Fs$ derivation on the same term variables and
with the same term $M$, using only $b$ free.

In the other direction, read $c(A,B)$ as constructor application
$c\,A\,B$ and each binary quantifier as one of kind
$\ast\Rightarrow\ast\Rightarrow\ast$. A projection instantiation
in $\Fs$ is an instantiation in $F_1$ followed by constructor
$\beta$-conversion. Thus $\Fs$ is contained in $F_1$ for typability,
and the remaining inclusions follow from the ordering of the
fragments. Example~\ref{ex:two} and Proposition~\ref{prop:jump}
give strictness at order zero.
\end{proof}

\begin{cor}\label{cor:applications}
Typability in $\Fs$ is undecidable. Every partial recursive
function $f:\N\rightharpoonup\N$ is nonuniformly representable in $\Fs$.
\end{cor}

\begin{proof}
Urzyczyn proved the two assertions for $\Fw$
\cite[Theorems~5.7 and~5.6]{U97}. The first transfers by equality of
the sets of terms. For the second, take his representing term $L$.
For each $n$ in the domain the application of $L$ to the Church
numeral for $n$ is typable. Apply Theorem~\ref{thm:main} separately
to each such application. Its normal form is unchanged, and for
$n$ outside the domain the same application has no normal form.
This is precisely nonuniform representation.
\end{proof}

\section{The strict hierarchy of endomorphisms}\label{sec:endo}

The two occurrences of $A$ in $A\to A$ are observed at different
values and tests in~\eqref{eq:arrow}. Equality of the two types
can therefore disappear in the collapse. We now use this equality
to force arbitrarily long iterations from a single typing.

\subsection{Closed normal witnesses}

Use the following operations on terms, always taking $x$ fresh.
\[
 \begin{aligned}
 \sq(f)&=\lambda x.f(fx),&
 \seed_0&=\K,& \seed_{r+1}&=\Dt,\\
 &&\tail_0(f)&=f,&
 \tail_{r+1}(f)&=\tail_r(f\,\seed_r).
 \end{aligned}
\]
In particular, $\tail_{r+1}(f)$ applies $f$ to $r$ copies of $\Dt$
and finally to $\K$, associating to the left. Put
\begin{equation}\label{eq:Mr}
 M_r=\lambda z f k.\,k\,(z\,\seed_r)\,(z\,\sq(f))\,(\tail_r(f)).
\end{equation}
This gives~\eqref{eq:Mone} at $r=1$. The terms are closed and
$\beta$-normal. Each application in the body is headed by a variable,
and $\K$ and $\Dt$ are themselves normal. In fact every closed
normal term is typable in $F_0$. Assign $\forall a.a$ to bound
variables. For a variable applied to normal arguments, first type
the arguments recursively and then instantiate the head at the
arrow type with those domains and any desired result. Abstractions
use the ordinary introduction rule.

Define $\kappa_0=\ast$ and
$\kappa_{j+1}=\kappa_j\Rightarrow\kappa_j$, of order $j+1$.
For a constructor of kind $\kappa_j$ define a type $L_j$ recursively
by
\[
 L_0(a)=a,\qquad
 L_{j+1}(H)=\forall p^{\kappa_j}.
      \big(L_j(p)\to L_j(Hp)\big).
\]
Here and below $L_j$ is a formula scheme, expanded in the displayed
type. For $H:\kappa_{j+1}$ write
$S_j(H)=\lambda p^{\kappa_j}.H(Hp)$.
Use the closed types and constructors
\[
 \begin{aligned}
 J&=\forall a^\ast.a\to a,&
 C&=\forall a^\ast b^\ast c^\ast.a\to b\to c\to J,\\
 I_0&=\lambda a^\ast.J\to a,&
 I_{j+1}&=\lambda H^{\kappa_{j+1}}.S_j(H).
 \end{aligned}
\]
Thus $I_j:\kappa_{j+1}$. Set
\[
 \sigma_r=\forall H^{\kappa_{r+1}}.
             \big(L_{r+1}(H)\to C\to J\big).
\]

\begin{lem}\label{lem:positive}
$\vdash_{F_{r+1}} M_r:\sigma_r\to\sigma_r$ for every $r\ge0$.
\end{lem}

\begin{proof}
With $f:L_{j+1}(H)$, instantiate $f$ first at $p$ and then at $Hp$.
The resulting arrows compose, giving
\[
 f:L_{j+1}(H)\vdash\sq(f):L_{j+1}(S_j(H)).
\]
We have $\K:L_1(I_0)$ by taking the second input to have type $J$.
Abstracting $f$ in the previous judgment and generalizing $H$ gives
$\Dt:L_{j+2}(I_{j+1})$. In particular $\seed_r:L_{r+1}(I_r)$.

Now give $z,f,k$ the types $\sigma_r,L_{r+1}(H),C$,
respectively. Instantiate $z$ at $I_r$ and $S_r(H)$ in the
two calls. Both results have type $C\to J$.
The third argument $\tail_r(f)$ has a type by induction on $r$.
At index $r+1$, instantiate the head of type $L_{r+2}(H)$ at $I_r$
and supply $\seed_r$. This gives $L_{r+1}(H I_r)$, as required for
the next index. At zero we already have a typed term.

Instantiate $k$ with the three argument types. Its result has type
$J$. Abstract $k$ and $f$, generalize $H$, and abstract $z$.
All constructor kinds used have order at most $r+1$.
\end{proof}

\subsection{How fast can constructor substitution grow?}

Define $e_0(n)=n$ and $e_{j+1}(n)=2^{e_j(n)}$.
For this subsection use a second height $d$ on \emph{raw}
constructors. Variables have height zero. Every other formation
rule, including each individual application, adds one to the maximum
of its children's heights. A redex $(\lambda X^\kappa.U)V$ with
$U:\iota$ has order $\ord(\kappa\Rightarrow\iota)$.
Write $\mathcal C_j$ for the constructors all of whose redexes
have order at most $j$. In particular $\mathcal C_0$ consists
of the normal constructors.

\begin{lem}[One pass]\label{lem:pass}
If $T\in\mathcal C_{j+1}$, then $T$ reduces to a constructor
$T'\in\mathcal C_j$ with $d(T')\le 2^{d(T)}$.
Consequently a constructor of order at most $r$, including its
subconstructors, has a normal form of raw height at most $e_r(d(T))$.
\end{lem}

\begin{proof}
Process immediate subconstructors recursively and rebuild the node.
At an application, contract the rebuilt node if it is a redex of
order greater than $j$. We prove along with the stated bound that
whenever this operation exposes a constructor abstraction at the
root of a term that was not an abstraction, the result kind has
order at most $j+1$.

Indeed suppose an application $F U$ is processed and $F'$ is an
abstraction of order greater than $j$. If $F$ was already an
abstraction, the original redex had order at most $j+1$.
Otherwise the extra induction assertion for $F$ gives the same
bound. Thus the contracted redex has order $j+1$. Its result kind
has order at most $j+1$, which proves the extra assertion, and its
formal parameter has order at most $j$. Write $F'=\lambda X.R$.
In $R[U'/X]$ every new redex comes from putting $U'$ in function
position at an occurrence of $X$. Such a redex has order at most
$j$. All other redexes already belonged to $R$ or $U'$.
This argument also covers a curried application whose head is
exposed by processing a shorter application.

A substitution at variable leaves satisfies
$d(R[U'/X])\le d(R)+d(U')$. Hence the contraction case has bound
\[
 d(R[U'/X])\le 2^{d(F)}+2^{d(U)}
          \le 2^{1+\max(d(F),d(U))}.
\]
For a node rebuilt without contraction, use
$1+2^m\le 2^{m+1}$ for the maximum child height $m$.
Variables satisfy the bound directly. Iterate the pass in descending
order to obtain the last assertion.
\end{proof}

For a type $A$ let $\spn(A)$ count arrows along the right spine
of its normal form, passing through quantifiers and stopping at
a variable head. Thus $\spn(A\to B)=1+\spn(B)$ and
$\spn(\forall X.A)=\spn(A)$. For a simultaneous substitution $s$
write $A[s]$ for its action, with normalization when needed.
Use $A[s^n][z]$ for $n$ applications of $s$ followed by $z$.

\begin{cor}\label{cor:growth}
Fix a type $A$ and two endosubstitutions $s,z$ of a finite list of
constructor variables, all of order at most $r$. There are constants
$a,b$ such that
\[
   \spn(A[s^n][z])\le e_r(a+bn)\qquad(n\ge0).
\]
\end{cor}

\begin{proof}
Perform the substitutions before reducing any constructor redex.
Each application of $s$ increases raw height by at most the maximum
raw height of its images. The corresponding bound for $z$ is
constant as well. Apply Lemma~\ref{lem:pass} and use the fact that
spine length is bounded by raw height in normal form.
\end{proof}

\subsection{Recovering the three calls}

We record the generation facts for the Curry rules, using normal
types throughout.

\begin{lem}[Generation and reduction in each $F_r$]\label{lem:generation}
\begin{enumerate}
\item If $\Gamma\vdash\lambda x.L:A$, then
$A=\forall\vec X.(P\to Q)$ and, on opening this prefix with
fresh variables, $\Gamma,x:P\vdash L:Q$.
\item If $z:\forall\vec X.(P\to Q)$ is in $\Gamma$ and
$\Gamma\vdash z:U\to V$, then $U=P[s]$ and $V=Q[s]$ for a
simultaneous constructor substitution $s$.
\item From $\Gamma\vdash LM:A$ one can recover premises
$\Gamma\vdash L:U\to V$ and $\Gamma\vdash M:U$.
\item Typing is preserved by term $\beta$-reduction. In particular,
if $L$ reduces to a term beginning with $d$ abstractions, then
$\Gamma\vdash L:A$ implies $\spn(A)\ge d$.
\end{enumerate}
\end{lem}

\begin{proof}
Type substitution preserves derivations by induction, taking
eigenvariables fresh. For (1) follow the rules above the introduction
of the abstraction towards the conclusion. Generalization adds
a prefix variable. Instantiation substitutes for the leading
variable in the body derivation. The arrow at the end of this prefix
survives each substitution. The same argument starting from the
variable rule proves (2), composing the substitutions. For (3)
follow the function and argument premises at the application rule.
Any extra parameters bound by subsequent generalizations can be
kept fresh, since they do not occur in $\Gamma$. Their result type
$V$ before generalization is all that is needed.

Term substitution also preserves typing by induction, renaming
eigenvariables first. For a redex at the application rule, (1)
and term substitution therefore give the contractum at the same
type. Reapply subsequent type rules and argue by induction for
reductions in a subterm. Repeated use of (1) now gives the bound
on $\spn$.
\end{proof}

\begin{lem}\label{lem:calls}
Suppose $\vdash_{F_r} M_r:A\to A$. Then for types $P,B$ and
substitutions $z_0,s$ on a common finite constructor context of
order at most $r$, one has
\begin{equation}\label{eq:calls}
 \vdash\seed_r:P[z_0],\qquad
 f:P\vdash\sq(f):P[s],\qquad
 f:P\vdash\tail_r(f):B .
\end{equation}
\end{lem}

\begin{proof}
Inverting the first abstraction leaves $z:A$ and a term
$\lambda f k.\cdots$ of type $A$. Thus
$A=\forall\vec X.(P\to R)$ by Lemma~\ref{lem:generation}(1).
Open the prefix and introduce $f:P$. Open any prefix before the
abstraction over $k$ as well. The three arguments of $k$ now have
typings in one context. In the first two, the head $z$ has the
original declaration $A$. Lemma~\ref{lem:generation}(2) makes
the two argument types instances of the same $P$ that was assigned
to $f$. This is the use of equality of input and output types.

Delete the unused assumptions from each argument derivation.
Unused assumptions may be deleted by direct induction, since deletion
preserves every freshness condition. Include the finitely many extra
constructor variables from these derivations in the common list and
extend each substitution by the identity on the other variables.
\end{proof}

\subsection{Iteration and separation}

Put $Q_0=\seed_r$, $Q_{n+1}=\sq(Q_n)$, with $r$ fixed.
\begin{lem}\label{lem:iteration}
The term $\tail_r(Q_n)$ reduces to
$\lambda x y_1\ldots y_{e_{r+1}(n)}.x$.
\end{lem}

\begin{proof}
Write $L^m U$ for $m$ iterated applications of $L$ to $U$.
By induction $Q_n U$ reduces to $\seed_r^{2^n}U$.
For $r=0$ use the definition of $Q_{n+1}$ under its initial
abstraction and the reduction
$\K^m x\to_\beta^*\lambda y_1\ldots y_m.x$. The case $Q_0=\K$
is immediate.

For $r\ge1$ the first argument is $\seed_{r-1}$. The result after
that application reduces to $\Dt^{2^n}\seed_{r-1}$.
For any $m$, $(\Dt^m L)U$ reduces to $L^{2^m}U$, by induction
using $\Dt L\to_\beta\sq(L)$. Each further argument thus replaces
the exponent $m$ by $2^m$ until we reach $\Dt^{e_r(n)}\K$.
Finally $\Dt^m\K$ reduces to
$\lambda x y_1\ldots y_{2^m}.x$, directly for $m=0$ and by
squaring for $m>0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:endo}]
Under the hypothesis of Lemma~\ref{lem:calls}, induction gives
\[
 \vdash Q_n:P[s^n][z_0].
\]
Indeed, apply $s^n$ and then $z_0$ to the second judgment
of~\eqref{eq:calls} and substitute $Q_n$ for $f$.
The same operation on the last judgment gives
$\vdash\tail_r(Q_n):B[s^n][z_0]$. Hence
\[
  1+e_{r+1}(n)\le\spn(B[s^n][z_0])\le e_r(a+bn)
\]
by Lemmas~\ref{lem:iteration} and~\ref{lem:generation} and
Corollary~\ref{cor:growth}. This fails for large $n$, since
$e_{r+1}(n)=e_r(2^n)$. Thus $M_r\notin\Endo(F_r)$.
Lemma~\ref{lem:positive} and inclusion give the exact least order.
Every finite derivation in $\Fw$ uses only finitely many kinds, which
gives the union assertion.
\end{proof}

\subsection{Quantifiers needed by finite iterators}

Call a leading quantifier \emph{active} when its bound variable
occurs in its body in normal form. The leading prefix ends at the
first node other than a quantifier. Write $B\preceq A$ when
$w:B\vdash w:A$.

\begin{cor}\label{cor:active}
Let $n\ge2$. In any $F_r$ typing of $\num n M_r$, the type
given to the argument $M_r$ at the application rule has an active
leading quantifier. So does the declaration of $h$ at the rule
introducing $\lambda h.\lambda x.h^n x$.
\end{cor}

\begin{proof}
First, $\vdash M_r:A\to B$ and $B\preceq A$ would give
$\vdash M_r:A\to A$. Invert the abstraction over $z$, apply term
substitution to $w:B\vdash w:A$ using the body, and abstract $z$.
This contradicts Theorem~\ref{thm:endo}.

Suppose the declaration $h:W$ has only vacuous leading
quantifiers. Every use of $h$ as a function must then have the same
arrow type $A\to B$, obtained by deleting that prefix. Indeed the
free variables of $W$ are fixed by the context, and the variable
rule followed by generalizations and instantiations can change
only vacuous quantifiers. Two adjacent calls in $h^n x$ imply
$B\preceq A$ by replaying the intervening type rules on $w:B$.
The freshness conditions still hold since the free constructor
variables of $B$ occur in $W$.

Take first the type $W$ of the argument at the application rule.
Lemma~\ref{lem:generation}(1) allows us to use it as the declaration
of $h$. Removing its vacuous prefix from the typing of $M_r$
contradicts the first paragraph. For the original declaration
at abstraction, the actual argument type can be $W[s]$, since
the arrow introduced there may subsequently be generalized and
instantiated. In this case $B[s]\preceq A[s]$ by type substitution.
Removing the vacuous prefix gives the same contradiction at the
substituted types.
\end{proof}

For $r\ge1$ these iterates are all typable in $F_r$ by
Theorem~\ref{thm:main} and Lemma~\ref{lem:positive}.
At order $r+1$ the single unquantified arrow
$\sigma_r\to\sigma_r$ suffices for $h$.

\section{The height of finite iterations}\label{sec:cost}

We prove Theorem~\ref{thm:height} for $N_n=\num n M_1$.
The numeral has $2n+3$ nodes and $M_1$ has $29$. Both are normal,
so the application at the root is the only redex. At order two,
give $M_1$ the type $\sigma_1\to\sigma_1$ from
Lemma~\ref{lem:positive}. The numeral uses $h:\sigma_1\to\sigma_1$
and $x:\sigma_1$. Increasing $n$ repeats an application rule with
the same judgment types. This proves the constant bound on $H_2$.

\subsection{First-order substitution with a height bound}

At order one, a normal type is an arrow, a universal type, or
$X(A_1,\ldots,A_k)$ for a variable of arity $k\ge0$.
Represent a constructor of arity $k$ by a \emph{template}, a
normal type with $k$ distinguished ground variables called slots.
To obtain the template, apply the constructor to $k$ fresh ground
variables and normalize. Conversely a template denotes the
constructor abstracting its slots in order. Substitution for $X$
amounts to plugging the substituted arguments into its template.
These descriptions agree because every occurrence of $X$ in a
first-order normal type is saturated. Even a partially applied
instantiating constructor is observed only after saturation.

Write $h(A)=\Ht(A)$, counting a slot as a leaf. The height of a
substitution is the maximum of $2$ and the heights of its templates,
so that identity templates are covered. Bound names are always
chosen fresh.

\begin{lem}[Trimming]\label{lem:trim}
Let $s$ be a first-order substitution.
\begin{enumerate}
\item If $s$ has height at most $b$ then $h(A[s])\le b\,h(A)$.
\item For $b\ge2$ replace every template of $s$ of height greater
than $b$ by the constant template $\forall a.a$, obtaining $s_b$.
Simultaneously for all types $A$ with $h(A[s])\le b$ one has
$A[s_b]=A[s]$.
\end{enumerate}
\end{lem}

\begin{proof}
Plugging arguments into a template gives height at most its height
plus the maximum height of the arguments. Indeed the slots are
ground leaves and plugging creates no redex. This proves (1) by
induction on $A$, extending the substitution by the identity under
a quantifier.

For (2), consider the case $A=X(A_1,\ldots,A_k)$. The template
for $X$ survives in full except that slot leaves are replaced by
nonempty trees. Its height is therefore at most $b$. For each slot
that occurs, $A_j[s]$ is a subtree of the result, so induction
applies to it. Arguments in absent slots do not affect the result.
The cases of arrows and quantifiers follow by induction, since the
identity template for a new binder has height at most two.
\end{proof}

We spell out the form of inversion used in counting heights.
A derivation of height at most $H$ below always means a bound on
the types in its judgments, with no bound on the number of rules.

\begin{lem}[Bounded inversion]\label{lem:bounded-inv}
Suppose an abstraction is introduced by a rule with premise
$\Delta,y:P\vdash L:Q$ in a derivation of height at most $H$.
Follow the resulting type through any sequence of generalizations
and instantiations to $\forall\vec X.(A\to B)$ in context $\Gamma$.
Open the final prefix with fresh names. If the types in $\Gamma$
and $A,B$ have height at most $b\ge2$, then
\[
       \Gamma,y:A\vdash L:B
\]
has a derivation of height at most $Hb$. The same holds if the
sequence is continued at a use of a variable declared with the
type of the abstraction, provided the abstraction is closed and
typed in the empty context. In this case the reconstructed outer
context is empty.
\end{lem}

\begin{proof}
Before bounding heights, the generation argument gives a single
simultaneous substitution $s$ with
\[
   \Delta[s]=\Gamma,\qquad P[s]=A,\qquad Q[s]=B .
\]
Indeed a generalization extends the current prefix, while an
instantiation composes the substitution with the one for the
opened binder. Free variables of the outer context remain fixed
through these operations, up to renaming. The same argument
continues through type rules on a variable whose declaration
was obtained this way. When working with the closed abstraction,
its own outer context is empty throughout. Lemma~\ref{lem:trim}(2)
preserves all three identities after replacing $s$ by $s_b$.
Apply $s_b$ once to the original premise derivation and use
Lemma~\ref{lem:trim}(1) at every judgment.
\end{proof}

\subsection{The lower bound}

Fix a first-order derivation of $N_n$ with height at most $H$,
$n\ge2$. We can assume the final term context empty by deleting
unused assumptions. In particular $H\ge2$. Work throughout with
fresh constructor names for parameters introduced in different
parts of the derivation. When recovering just the premises of an
application, we can retain these parameters and use the original
premises without changing any heights.

At the application of the numeral to $M_1$, let $W$ be the common
argument type. Invert $\lambda h$ by Lemma~\ref{lem:bounded-inv}
with $b=H$. The derivation for the body now has height at most
$H^2$ and $h:W$. We only need the body at the introduction of
$\lambda x$, so take its premise directly. This gives a derivation
for $h^n x$ within the same bound.

Index the $n$ calls of $h$ from the inside out. At call $i$ its
arrow has the form $A_i\to B_i$ with both heights at most $H^2$.
The actual derivation of $M_1:W$ had height at most $H$.
Continue its type rules through the variable use at call $i$.
By Lemma~\ref{lem:bounded-inv} with $b=H^2$, we obtain the body of
the abstraction over $z$ at height at most $H^3$, with
$z:A_i$ and result $B_i$. Write
\[
 B_i=\forall\vec Y_i.(T_i\to R_i)
\]
by generation. Invert $\lambda f$ with $b=H^2$ again, since $A_i$
and the parts of $B_i$ have height at most $H^2$. The height is
now at most $H^5$. Take the premise at $\lambda k$ directly.
Thus we have the three calls of~\eqref{eq:Mone} with
$z:A_i,f:T_i$ and heights bounded by $H^5$.

For $i\ge2$, the preceding result $B_{i-1}$ was taken to $A_i$
by type rules between the two applications. Continue these rules
by the ones that give $z$ its function type in either call. The
argument type in that call is an instance of $T_{i-1}$.
To see this along an arbitrarily long sequence of type rules, fix
the parameter list in which $T_{i-1}$ was opened as the source of a
substitution $u$. The invariant is that, on opening the current
prefix, the arrow domain is $T_{i-1}[u]$. Start with the identity.
Generalization keeps the parameter as a name in the opened prefix.
Instantiation postcomposes $u$ with the substitution for that name.
Passing to more parameters postcomposes $u$ with weakening.
Variables needed only in earlier derivations can be retained as
fresh parameters. At the function use of $z$ the prefix has been
removed. Its argument type has height at most $H^5$, so we can
now trim $u$ to height $H^5$.

Use the first call of $z$ at index $n$, the second calls at the
intermediate indices, and the last argument of $k$ at index one.
After deleting unused assumptions the resulting judgments are
\begin{equation}\label{eq:finite}
 \vdash\Dt:T_{n-1}[d_n],\qquad
 f:T_i\vdash\sq(f):T_{i-1}[s_i]\quad(2\le i<n),\qquad
 f:T_1\vdash f\K:B .
\end{equation}
Here $d_n$, the $s_i$, and $B$ all have height at most $H^5$.
The lists of constructor variables at different indices may differ.
Each substitution goes from the list at the preceding index to
the list at the current one.

Starting with $\Dt$, substitute successively in decreasing order
of $i$, as in the proof of Theorem~\ref{thm:endo}. We get
\[
 \vdash Q_{n-2}\K:B[s_2]\cdots[s_{n-1}][d_n]
\]
with $Q_0=\Dt$. Its type has height at most $(H^5)^n$
by Lemma~\ref{lem:trim}(1), including the factor for $B$ itself.
Lemma~\ref{lem:iteration} gives $1+2^{2^{n-2}}$ leading
abstractions. Since height includes a leaf after the last arrow,
\[
                2^{2^{n-2}}+2\le H^{5n}.
\]

\subsection{A finite family of compatible types}

For the upper bound we exhibit a single declaration of $h$ whose
instances fit together for exactly the chain we need.
Put $m=n+1$. Use an $m$-ary variable $\gamma$ and binary variables
$\vec r=(r_0,\ldots,r_{m-1})$. Write $\vec s$ for the tail of
$\vec r$. In this subsection $p$ ranges over unary templates.
Selectors act pointwise on templates, so $r(p,q)$ denotes the
template $a\mapsto r(p(a),q(a))$. Write $p^2(a)=p(p(a))$.
Define the following operations on templates.
\begin{align*}
 E_0(\vec r;p)&=p^2,\\
 E_{i+1}(\vec r;p)
   &=r_0\big(p^2,E_i(\vec s;E_i(\vec s;p))\big),\\
 V(\gamma,\vec r;p)
   &=\gamma\big(E_0(\vec r;p),\ldots,E_{m-1}(\vec r;p)\big),\\
 U(\gamma,\vec r;p)
   &=r_0\big(p^2,V(\gamma,\vec s;V(\gamma,\vec s;p))\big).
\end{align*}
The expression $E_i$ needs only $i$ binary variables, so $V$
needs just the first $m-1$ variables of its list.
These are operations in the metalanguage. Once expanded, each
expression is a first-order template.

Abbreviate
\[
 L(p)=\forall a.a\to p(a),\qquad
 T(G)=\forall p.\big(L(p)\to L(G(p))\big).
\]
In $T(G)$ we expand $G$ on the unary variable $p$.
Put $\bot=\forall a.a$, $C_0=\bot$,
$C_{j+1}=\forall a.(a\to C_j)$ and $R=C_3\to\bot$.
Use the types
\[
 \begin{aligned}
 A_\gamma&=\forall\vec r.\big(T(U(\gamma,\vec r;-))\to R\big),\\
 B_\gamma&=\forall\vec r.\big(T(V(\gamma,\vec r;-))\to R\big),\\
 W&=\forall\gamma.(A_\gamma\to B_\gamma).
 \end{aligned}
\]
Use the same order for the two prefixes, say $r_{m-1},\ldots,r_0$.

\begin{lem}\label{lem:table}
We have $\vdash_{F_1}M_1:W$. For the $m$-ary projections
$\pi_i$ numbered from zero,
$A_{\pi_i}=B_{\pi_{i+1}}$ whenever $0\le i<m-1$.
\end{lem}

\begin{proof}
Fix $\gamma,\vec r$ and abbreviate $V(\gamma,\vec r;-)$ to $V$.
Give $z,f,k$ the types $A_\gamma,T(V),C_3$.
In $z\Dt$ choose the first binary projection for $r_0$ and arbitrary
projections for the other coordinates. The required input type is
$T(p\mapsto p^2)$, a type of $\Dt$. In $z\,\sq(f)$ use the second
projection for $r_0$ and the current $r_0,\ldots,r_{m-2}$ for the
remaining coordinates. The input type is now
$T(p\mapsto V(V(p)))$. This is the type of $\sq(f)$ obtained by
composing the two instances of $f$ at $p$ and $V(p)$.
Both calls of $z$ thus give $R$.
In $f\K$ instantiate $p$ by $a\mapsto\bot\to a$, so that
$\K:L(p)$. The variable $k$ accepts these three results by
instantiating one ground variable before each application.
Abstract $k,f$, generalize $\vec r$, abstract $z$, and generalize
$\gamma$. This gives $M_1:W$.

For the identity of types, substituting $\pi_i$ into $U$
gives $r_0(p^2,E_i(\vec s;E_i(\vec s;p)))=E_{i+1}(\vec r;p)$.
The latter is the result of substituting $\pi_{i+1}$ into $V$.
The identical quantifier prefixes give the asserted equality.
\end{proof}

Consequently the numeral can take $h:W$, $x:B_{\pi_n}$
and use the instances of $h$ at
$\pi_{n-1},\ldots,\pi_0$ in that order from the inside out.
Each call goes from $B_{\pi_{i+1}}$ to $B_{\pi_i}$. Thus
$\vdash_{F_1}N_n:B_{\pi_n}\to B_{\pi_0}$, also for $n=0$
with no calls.

\subsection{Estimating the construction}

Put $P_i=2^{2^{i+1}}-1$ and $S=P_{m+1}$.
Then $P_0=3$ and $P_{i+1}=P_i^2+2P_i$. All selector templates
used above, including partially instantiated lists of selectors,
are variables or projections of height at most two. Plugging
therefore gives
\[
 h(p^2)\le 2h(p),\qquad
 h(E_i(\vec r;p))\le P_i h(p).
\]
For the induction step use
$\max(2,P_i^2)h(p)+2\le P_{i+1}h(p)$.
The same calculation gives
\[
 h(V(p))\le P_m h(p),\qquad
 h(U(p)),\ h(V(V(p)))\le S h(p).
\]

For clarity we bound the intermediate types as well. We have
$h(L(p))\le h(p)+3$ and $h(T(G))\le h(G(p_0))+9$ for the
template $p_0$ of a fresh unary variable, of height two. Hence
the three types $T(U),T(V),T(V\circ V)$ have height at most
$2S+9$. Since $h(C_3)=8$ and $h(R)=9$, the two sides $A_\gamma$
and $B_\gamma$, including intermediate instances of their binary
prefixes, have height at most $2S+m+10$, and $h(W)\le2S+m+12$.

Before weakening into the enclosing context, the indicated closed
derivations for $\Dt,\K$ use heights at most $20$. The outer
assumptions are covered by the preceding estimates.
In $\sq(f)$, the domains and codomains of the two instances of $f$
are the three $L$-types at $p_0,V(p_0),V(V(p_0))$, of height at
most $2S+3$. In $f\K$ the template $a\mapsto\bot\to a$ has height
three, so the resulting $L$-type has height at most $3S+3$.
The three instances of $k$ consequently have heights at most
$\max(10,3S+4)$. The two abstractions in the numeral use height
at most $2S+m+13$. All these estimates are bounded by
$8S+m+80\le16S$, since $S\ge m+15$.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:height}]
The construction gives $H_1(N_n)\le16S<16\cdot2^{2^{n+3}}$.
The lower bound gives
$\log_2 H_1(N_n)\ge 2^{n-2}/(5n)$ for $n\ge2$.
Taking logarithms once more proves the asymptotic statement.
For $n\ge18$ we even have
$H_1(N_n)>2^{2^{\lfloor n/2\rfloor}}$, since
$20n<2^{\lfloor n/2\rfloor}$ there (check $18,19$ and increase
$n$ by two).
\end{proof}

\section{Formal verification}\label{sec:lean}

The Lean~4 development uses a single datatype \texttt{Tm} of
untyped terms with de Bruijn indices. The datatype \texttt{Con} is
indexed by a list of kinds and a result kind. The relation
\texttt{Con.Conv} is the congruence generated by constructor $\beta$.
The source judgment \texttt{Omega} implements Section~\ref{sec:typing}.
The generalization premise weakens the whole term context by one
fresh constructor variable. The relation \texttt{Ranked} checks the order of the constructors
in judgment results, abstraction domains and instantiation arguments,
including the kinds of quantified variables. For open terms
\texttt{TypAt} also checks every assumption in the final context.
All theorem names below are in the namespace \texttt{FomegaCollapse}.

\paragraph{Collapse.}
The target judgment \texttt{Has} implements first-order type assignment
with normal types. The restricted relation \texttt{Target.Mini}
allows only binary generalization, uses \texttt{Target.Pick} for
instantiation and requires \texttt{Target.Binary} for abstraction
domains. The constructor context \texttt{Target.OnlyBase} has just
one nullary variable. From \texttt{Omega} $\Gamma\;m\;A$ the theorem
\texttt{binary\_collapse} gives
\[
 \begin{aligned}
 \exists\,\Delta\,B,\quad
   &\Delta.\mathrm{length}=\Gamma.\mathrm{length}
       \ \land\ \texttt{Target.BinaryCtx}\ \Delta\\
   &{}\land\ \texttt{Target.Binary}\ B
       \ \land\ \texttt{Target.Mini}\ \Delta\ m\ B .
 \end{aligned}
\]
Both $\Delta$ and $B$ are over \texttt{Target.OnlyBase}.
The theorem \texttt{Target.Mini.binary} propagates the binary
restriction through derivations. The proof uses a single countable
world, with even and odd positions for a world and an added block.
The predicate \texttt{Good} expresses $\Vdash$.
The constructions of Sections~\ref{sec:families}--\ref{sec:constructors}
supply a model for \texttt{Omega.interpret}, the derivation induction
of Lemma~\ref{lem:fund}. Extraction assigns $\pi_0$ to every
external coordinate. The reverse translation
\texttt{Target.Mini.toOmega} verifies the projection reductions.
Theorems \texttt{typability\_iff\_at} and \texttt{collapse\_at\_order}
give the equivalences at each context length, the latter for every
finite order at least one.

\paragraph{Separation.}
For \texttt{Tm.witness} $r$, the theorem
\texttt{endomorphism\_separation} proves closedness, normality and
separation at the two adjacent orders. Theorem
\texttt{witness\_order\_zero} gives an ordinary typing in $F_0$.
The equivalence in Theorem~\ref{thm:endo} is
\texttt{witness\_exact\_order}.
The positive derivation uses the closed type
\texttt{Positive.sigma} $r\;[\,]$.
The negative proof extracts~\eqref{eq:calls} and uses
\texttt{Steps.chain\_normal} for the reduction in
Lemma~\ref{lem:iteration}. It computes spine length by interpreting
the ground kind in $\N$, an arrow by the successor of its codomain,
and a quantifier by evaluation at the constant zero of the bound
kind. The functions interpreting free constructor variables also
return zero. This interpretation respects conversion and agrees
with counting arrows in the normal form.
The theorems \texttt{Ranked.active\_prefix} and
\texttt{Ranked.active\_parameter} give the two assertions of
Corollary~\ref{cor:active}. The latter takes as input the substitution
relating the declaration at abstraction to the argument type.
Theorem \texttt{Ranked.active\_domain} also accepts the domain
relation obtained by inversion.

\paragraph{Height.}
The function \texttt{Spine.nf} normalizes constructors by the
descending passes of Lemma~\ref{lem:pass}. The equivalence
\texttt{Spine.conv\_iff\_nf} uses confluence by parallel reduction.
We specialize \texttt{Measured} to the weight
\texttt{normalHeight}, which normalizes before measuring height. Theorem \texttt{height\_one\_iff} relates this bound
at order one to the bound in the template syntax. In particular
both orders in \texttt{height\_separation} use the same definition
of height. Theorem \texttt{example\_shape} verifies the node
count and the two normal children of the root redex.
Theorem \texttt{exact\_height\_bounds} gives the minimum with the
two inequalities of Theorem~\ref{thm:height}, together with
$2^{2^{\lfloor n/2\rfloor}}\le H_1(N_n)$ for $n\ge18$.
Writing $\ell(a)=\lfloor\log_2 a\rfloor$, the theorem
\texttt{height\_loglog} checks the discrete estimate
\[
 n-\ell(n)-6\le\ell(\ell(H_1(N_n)))\le n+3\qquad(n\ge2).
\]

\paragraph{Further statements and checking.}
The judgment \texttt{TwoExample.DDK} implements the typing in
Example~\ref{ex:two}. Theorems \texttt{Ranked.no\_DDK} and
\texttt{TwoRigid.no\_DDK} prove Proposition~\ref{prop:jump}.
Theorem \texttt{one\_projection\_iff} gives Proposition~\ref{prop:single}
at each term-context length. Theorem \texttt{Matrix.threshold} checks the
order threshold in Proposition~\ref{prop:matrix}.
The repository uses Lean~4.36.0 with no external package dependencies.
Running \texttt{bash verify.sh} builds the proof, prints the statements
and axiom dependencies, and exports the safe project declarations with
their dependencies. It checks the export with the Lean kernel and
with Nanoda, allowing only \texttt{propext}, \texttt{Classical.choice}
and \texttt{Quot.sound}.

\appendix
\section{Four constructor equations}\label{sec:matrix}

Here is an obstruction to proving the collapse by changing the kinds
of variables in a fixed unification problem. We use Malecki's syntax
for elementary equations \cite[Definitions~17, 20 and~21]{Malecki}.
There are no constructor abstractions in the equations.
The symbol $\Pi_\iota Y$ is a quantifier applied to a constructor of
kind $\iota\Rightarrow\ast$. In our syntax it reads
$\forall a^\iota.Ya$.

Let $A=Z\to Z$ and $C=\Pi_\ast Y$, where $Z:\ast$ and
$Y:\ast\Rightarrow\ast$. For an intermediate kind $\tau$ set
\[
 X:\ast\Rightarrow\ast\Rightarrow\tau,\qquad
 G_0,G_1:\tau\Rightarrow\ast.
\]
Consider the four equations
\begin{equation}\label{eq:matrix}
 \begin{pmatrix}
  G_0(XAC)&G_1(XAC)\\
  G_0(XCA)&G_1(XCA)
 \end{pmatrix}
 =
 \begin{pmatrix} A&C\\ C&A\end{pmatrix}.
\end{equation}
Each occurrence of $X$ has two arguments, each $G_i$ has one,
$Z$ has none and $Y$ has one by the convention for $\Pi$.
One can write a single compatibly homogeneous equation with identical
variable sets on both sides. Join the four entries on each side by
arrows in the same order and use the common final tail
$G_0(XAC)\to G_1(XAC)$. Injectivity of arrows under constructor
conversion makes this one equation equivalent to the four above.

\begin{prop}\label{prop:matrix}
The least possible maximum order of the three unknowns $X,G_0,G_1$
in a solution of~\eqref{eq:matrix} is three. This holds for every
arrow $A$ and every universal type $C$.
\end{prop}

\begin{proof}
Take $\tau=(\ast\Rightarrow\ast\Rightarrow\ast)\Rightarrow\ast$
and use
\[
 X=\lambda u v f.fuv,\qquad G_i=\lambda p.p\pi_i.
\]
For the elementary equation a closed solution is obtained by also
setting $Z=\Pi_\ast(\lambda a.a)$ and $Y=\lambda a.a$.
Conversely, if both $G_i$ have order at most two, then $\tau$ has
order at most one. We show impossibility even for open solutions.

Interpret $\ast$ by $\N$ and function kinds by full function sets.
Interpret every arrow by $0$, every quantified type by $1$ and
each free variable by the constant zero of its kind. Application
and abstraction have their ordinary interpretations, so constructor
conversion preserves denotations. Lift the following two relations
from the ground kind to every function kind, requiring related
functions to send related inputs to related outputs.
\[
  a\le_\ast b\ \Longleftrightarrow\ a\le b,\qquad
  R_\ast(a,b,c,d)\ \Longleftrightarrow\
        a\le b\ \text{or}\ c\le d .
\]
Each constructor preserves both relations by structural induction
in related environments. The constant values above are related to
themselves.

For $\ord(\tau)\le1$ we have
\[
 R_\tau(f,g,h,k)\quad\Longrightarrow\quad
       f\le_\tau g\ \text{or}\ h\le_\tau k .
\]
Indeed $\tau$ has only ground arguments. If $f\not\le_\tau g$,
choose tuples $\vec a\le\vec b$ witnessing this. For any
$\vec c\le\vec d$ the four tuples are coordinatewise related
by $R_\ast$, so $h(\vec c)\le k(\vec d)$.

With $f=X(0,1)$ and $g=X(1,0)$, preservation of $R$ on
$(0,1,1,0)$ and $(1,0,0,1)$ gives $R_\tau(f,g,g,f)$.
Thus $f\le_\tau g$ or $g\le_\tau f$. The first possibility
contradicts preservation of $\le$ by $G_1$ and the second by
$G_0$, since their outputs in~\eqref{eq:matrix} have opposite
orders.
\end{proof}

We spell out the connection with \cite[Definition~33 and
Example~2]{Malecki}. As required by preservation of functionality,
$\rho$ sends a kind with $n$ arguments to the kind with $n$ ground
arguments and ground result. The resulting contextual transformations
$\rho_m$ leave the application and arrow syntax fixed and assign
variable kinds of order at most two. In fact the argument applies to
every well-kinded reassignment with this order bound and the same
syntax. The kind of $Y$ fixes the annotation of $\Pi$, so all
occurrences of $C$ still agree and have a quantifier at the head.
The obstruction persists if the substitution images are allowed
separate contexts in \cite[Definition~9]{Malecki}. Give the free
variables of different substitution images disjoint names. Forgetting
these renamings preserves and reflects each $\beta$-redex, so a
reduction exposing an arrow or quantifier lifts with the same head.
By confluence the four left sides still expose respectively an arrow,
a quantifier, a quantifier and an arrow. Those heads alone give
the numerical contradiction above. Thus the solvability conclusion of \cite[Proposition~43 and
Corollary~44]{Malecki} fails for this equation. The proof of Theorem~\ref{thm:main} changes both the structure
of the types and the positions of the type rules.

\section{Sharpness of the instantiation rule}\label{sec:jump}

Example~\ref{ex:two} uses a binary variable as well as the two
projections. We show that the term needs all three options in the
instantiation rule of $\Fs$. We also give a proof of Urzyczyn's
result \cite[Lemma~2.2]{U95} for System~$F$.

\begin{prop}\label{prop:jump}
The term $\Dt\Dt\K$ is untypable in $F_0$. It is also untypable
in $\Fs$ with instantiation restricted to $\pi_0,\pi_1$.
\end{prop}

\paragraph{A common reduction of the typing problem.}
In either system, a typing would give types $T,P$ such that
\begin{equation}\label{eq:shared}
   \vdash\Dt:T,\qquad \vdash\K:P,\qquad
   d:T,x:P\vdash d(d x):Q
\end{equation}
for some $Q$. To see this, recover the last application premises
$\Dt\Dt:P\to Q$ and $\K:P$. At the earlier application let $T$
be the type of the second $\Dt$. Inverting the first $\Dt$ gives
$d:T\vdash\lambda x.d(d x):B$ for the immediate application result
$B$. Follow the type rules taking $B$ to $P\to Q$.
Each generalization along this path must eventually be opened,
since the final type is an arrow. Pair it with the instantiation
that opens it, starting with adjacent generalization and
instantiation rules. Perform the corresponding
substitution in both $\Dt:T$ and the body derivation, so that even
parameters shared with $T$ are treated consistently. The remaining
instantiations of the prefix of $B$ act directly on the body
judgment. Invert the abstraction over $x$ to obtain~\eqref{eq:shared},
using $T$ for the resulting common type. In the projection
fragment these substitutions send variables only to projections,
leaving every other instantiation argument unchanged.

In~\eqref{eq:shared} let $U$ be the type of $d x$ accepted by the
outer call, so $d:U\to V$ for some $V$. At the application forming
$d x$ let $d:A'\to B'$. Replaying variable uses gives
\[
   \vdash\Dt:A'\to B',\qquad
   \vdash\K:A',\qquad \vdash\Dt:U\to V,\qquad
   \vdash\Dt\K:U.
\]
Here $U$ is obtained from $B'$ by type rules with $d:T,x:P$
still in the context.

\subsection{System F}

Give each free type variable a weight in $\N$. Define
\[
 w_\rho(a)=\rho(a),\qquad
 w_\rho(X\to Y)=1+w_\rho(Y),\qquad
 w_\rho(\forall a.X)=w_{\rho[a\mapsto0]}(X).
\]
Each weight expression is a constant or a constant plus one
variable weight. Instantiation can only increase a weight, since
it replaces a zero by a nonnegative weight. At a generalization
we may evaluate the premise with the new variable at zero.
Thus the weight of a variable use is at least that of its
declaration, at every valuation.

For $A=\forall\vec p.(X\to Y)$, consider the pairs
\[
 \mathcal E_\rho(A)=
  \{(w_{\rho,\vec u}(X),w_{\rho,\vec u}(Y)):
                          \vec u\in\N^{|\vec p|}\},
\]
where $\vec u$ assigns the prefix variables. For a substitution $s$
put $\rho_s(a)=w_\rho(s(a))$. Direct induction gives
\[
 w_\rho(X[s])=w_{\rho_s}(X),\qquad
 \mathcal E_\rho(A[s])=\mathcal E_{\rho_s}(A).
\]
The second identity uses the displayed arrow form of $A$.
Instantiating a leading variable restricts the pairs by choosing
its weight. Generalization takes their union over the new weight.
Every arrow obtained by using a variable of type $A$ therefore
gives a pair in $\mathcal E_\rho(A)$, since no free variable of
its declaration can be generalized.
It follows that an inequality on all pairs at all valuations persists
under both rules. A typing of $\K$ makes the second entry strictly
larger than the first in every pair, by inversion of both abstractions
and the weight inequality for the returned variable.

Write $T=\forall\vec a.(A\to B)$. Both $A'$ and $U$ are instances
of $A$. Inverting the second $\Dt$ at $T$ gives
$f:A\vdash\lambda y.f(fy):B$. After its prefix, $A$ must have an
arrow. A free variable head could not serve as a function in the
body, while a variable bound in the prefix would stay bound after
the substitution giving $A'$ and could not type $\K$.
Write $A=\forall\vec p.(X\to Y)$.

Use the substitution giving $A'$ to value the free variables of
$A$, taking the weights of the substituted types at zero. At this
valuation every pair of $\mathcal E_\rho(A)$ has strictly increasing
entries, since $\K:A'$. The two calls in $f(fy)$ give pairs
$(a,b),(c,d)$ with $b\le c$. To see the inequality, start at the
domain of the outer call and follow the intervening type rules
backwards towards the result of the inner call. At a generalization
extend the valuation by zero on its eigenvariable, preserving
weight exactly. At an instantiation the weight cannot increase in
this backwards direction. The choices leave the valuation on $A$
fixed, by the freshness condition.

Thus $a<c$. The weight of $X$ must depend on a prefix variable,
since it takes two different values with the outer valuation fixed.
It is therefore $u_j+c_0$ for some $j,c_0$. By increasing $u_j$
alone, strict increase of every pair forces the weight of $Y$ to
be $u_j+c_1$ with $c_1>c_0$. The constants and the coordinate
come from the syntax. At \emph{every} valuation every pair now has
the same increment $\delta=c_1-c_0>0$. This is also true for every
substitution instance of $A$.

In particular $A'$ has increment $\delta$. Inverting
$\Dt:A'\to B'$ shows that every pair for $B'$ has increment at
least $2\delta$. Indeed open the prefix of $B'$ with arbitrary
weights and consider a pair $(a,b)$. In $f(fy)$ the declaration
of $y$ has weight $a$. The first domain has weight at least $a$,
the second at least $a+\delta$, and the second result at least
$a+2\delta$. As above, extend valuations backwards by zero at any
intervening generalizations, including those on the final result.
The body weight $b$ is therefore at least $a+2\delta$.
This inequality persists from $B'$ to $U$.
But $U$ is an instance of $A$, with increment exactly $\delta$.
This proves the first assertion of Proposition~\ref{prop:jump}.

\subsection{Projections without variable instantiation}

In this fragment the free constructor variables in the type of a
term headed by a term variable $f$ are among those of its declaration.
This follows by induction on the derivation. Application takes the
codomain, generalization removes a variable, and a projection
introduces no free variables.

Apply this observation first to the use $d:A'\to B'$ and then to
$f(fy)$ in the inversion of $\Dt:A'\to B'$. We obtain
\[
 B'=\forall\vec r.(S\to C),\qquad
 \FV(C)\subseteq\FV(A')\subseteq\FV(T)
\]
with $\vec r$ chosen fresh. The body type $C$ is independent of
$\vec r$. Type rules taking $B'$ to $U$ cannot generalize variables
of $T$, so $U$ still has the form $\forall\vec s.(R\to C)$ with
the same $C$ independent of $\vec s$.

From here on we may work in $F_1$.
Now $\Dt:U\to V$ gives a composition $u(u y)$ with $u:U$.
Each call of $u$ has codomain $C$. If the outer call has domain
$R'$, the inner result must pass from $C$ to $R'$ by type rules.
Hence $\spn(C)\le\spn(R')$, since first-order instantiation preserves
every visible arrow of the right spine. On the other hand, replay
the outer use of $u$ on $\Dt\K:U$ to obtain
$\Dt\K:R'\to C$. The term reduces to $\lambda x y z.x$.
Every use of $x:R'$ has spine length at least $\spn(R')$.
Inverting the two further abstractions therefore gives
$\spn(C)\ge\spn(R')+2$, a contradiction. This proves the second
assertion.

\clearpage
\subsection{Variables and a single projection}

Protin and Ferreira \cite[Section~2]{PF} recover simple typability
from atomic polymorphism by erasing quantifiers and identifying all
type variables. The same idea applies here once we choose a uniform
interpretation for the binary variables.

\begin{prop}\label{prop:single}
If instantiation in $\Fs$ permits binary variables and only one
fixed projection $\pi_i$, the typable terms are exactly the simply
typable terms. In particular $\Dt\Dt\K$ is untypable.
\end{prop}

\begin{proof}
Erase all quantifiers and interpret every binary variable by
$\pi_i$. Explicitly, send $b$ to a simple base type, preserve
arrows, erase $\forall c.A$ to the erasure of $A$, and erase
$c(A_0,A_1)$ to the erasure of $A_i$. Instantiating by a variable
or by $\pi_i$ leaves the erasure unchanged, by induction on types.
Erasing a derivation therefore gives a simple typing of the same
term in a context of the same length. Conversely, a simple typing
can use $b$ for all its base types. The last assertion follows
from Proposition~\ref{prop:jump}, since simple typings are
System~$F$ typings.
\end{proof}


\begin{thebibliography}{10}

\bibitem{Berline}
Chantal Berline.
Graph models of $\lambda$-calculus at work, and variations.
\emph{Mathematical Structures in Computer Science} 16(2), 185--221, 2006.
\doi{10.1017/S0960129506005123}.

\bibitem{Paiva}
Valeria Correa Vaz de Paiva.
\emph{The Dialectica Categories}.
Technical Report UCAM-CL-TR-213, University of Cambridge Computer
Laboratory, 1991.
\url{https://www.cst.cam.ac.uk/techreports/UCAM-CL-TR-213.pdf}.

\bibitem{Girard}
Jean-Yves Girard.
The system $F$ of variable types, fifteen years later.
\emph{Theoretical Computer Science} 45, 159--192, 1986.
\doi{10.1016/0304-3975(86)90044-7}.

\bibitem{Hyland}
J.~M.~E. Hyland.
A small complete category.
\emph{Annals of Pure and Applied Logic} 40, 135--165, 1988.
\doi{10.1016/0168-0072(88)90018-8}.

\bibitem{Malecki}
Sophie Malecki.
Proofs in system $\Fw$ can be done in system $F_\omega^1$.
In \emph{Computer Science Logic, CSL '96}, LNCS 1258, 297--315.
Springer, 1997.
\doi{10.1007/3-540-63172-0_46}.

\bibitem{PF}
M.~Clarence Protin and Gilda Ferreira.
Typability and type inference in atomic polymorphism.
\emph{Logical Methods in Computer Science} 18(3), article~22, 2022.
\doi{10.46298/LMCS-18(3:22)2022}.

\bibitem{Uemura}
Taichi Uemura.
Cubical assemblies, a univalent and impredicative universe and a
failure of propositional resizing.
In \emph{Types for Proofs and Programs, TYPES 2018}, LIPIcs 130,
article~7, 2019.
\doi{10.4230/LIPIcs.TYPES.2018.7}.

\bibitem{TLCA}
Pawe{\l} Urzyczyn.
Problem~12, \emph{TLCA List of Open Problems}, submitted in 1993.
\url{https://tlca.di.unito.it/opltlca/opltlcasu19.html}.

\bibitem{U95}
Pawe{\l} Urzyczyn.
Positive recursive type assignment.
In \emph{Mathematical Foundations of Computer Science 1995},
LNCS 969, 382--391. Springer, 1995.
\doi{10.1007/3-540-60246-1_144}.

\bibitem{U97}
Pawe{\l} Urzyczyn.
Type reconstruction in $\Fw$.
\emph{Mathematical Structures in Computer Science} 7(4), 329--358, 1997.
\doi{10.1017/S0960129597002302}.

\end{thebibliography}
\end{document}